\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,geometry,xcolor,microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{19,76,96}
\definecolor{ochre}{RGB}{146,62,29}
\usepackage[colorlinks,allcolors=ink,pdfauthor={},pdftitle={Two independent pairs from powers of the controlled-sign tensor}]{hyperref}
\usepackage{bookmark}
\pdftrailerid{}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\mathbb K}
\newcommand{\CZ}{T_{\mathrm{CZ}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\GL}{GL}

\newcommand{\trp}{^{\mathsf T}}
\newcommand{\E}{\mathcal E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Two independent pairs from powers\\[4pt] of the controlled-sign tensor\par}
\end{center}
\begin{abstract}
Given $h$ copies of the controlled-sign tensor, how large can two
independent maximally entangled pairs be if each of four parties
applies one linear map? Write $N=2^h$. The target dimensions satisfy
$m+l\le N+1$. Over every field of characteristic different from two,
we prove that equality is attainable precisely when $\min(m,l)\le2$.
In particular three copies cannot give dimensions $4$ and $5$,
answering a question of Eto. We give an integral construction of
$4$ and $4$, so the maximum product for three copies is exactly $16$,
including over the rationals.

Equality forces arbitrary local maps into two disjoint-support
systems. Translations and a two-by-two sign test constrain these
systems for binary character tables. For general invertible coefficient
matrices we compute the codimension of every boundary locus and its
order of probability over growing finite fields. We also develop
a test one step below the boundary. A finite calculation with this
test determines all attainable pairs for three copies over $\F_3$.
The other results require no computer verification.
\end{abstract}

\tableofcontents

\section{The extraction problem}

A single factor $(-1)^{xy}$ couples two otherwise independent
binary pairs. With the four positions ordered as $a,a',b,b'$, put
\[
 \begin{aligned}
 \CZ&=\sum_{x,y\in\{0,1\}}(-1)^{xy} e_x\otimes e_x\otimes e_y\otimes e_y,\\
 X_{m,l}&=\sum_{i=1}^m\sum_{j=1}^l e_i\otimes e_i\otimes e_j\otimes e_j.
\end{aligned}
\]
We allow one linear map at each position, with no auxiliary system.
Write $S\leq T$ if their tensor product takes $T$ to $S$. In a tensor
power we collect like positions together, so each of the four maps
can act jointly on all its copies. The $e_i$ denote standard basis
vectors in the corresponding spaces. All dimensions are positive.
Scalars lie in a field $\K$ specified in each result.

In Appendix C of \cite{Eto}, Eto constructs a restriction to
$X_{4,5}$ from three copies of a family in which one coefficient is
a parameter $\kappa$. The formula works for rational $\kappa\ne0,-1$.
At $\kappa=-1$ one obtains $\CZ$ up to exchanging basis labels.
The question following Corollary C.6 there asks whether another choice
of maps can achieve $4,5$ in this exceptional case. The obstruction
turns out to apply to a full boundary of the problem.

\begin{theorem}\label{thm:main}
Suppose $\operatorname{char}\K\ne2$, $h\geq1$ and $N=2^h$.
If $X_{m,l}\leq\CZ^{\otimes h}$, then $m+l\leq N+1$. On the line
$m+l=N+1$ the complete list of attainable ordered pairs, up to
interchange, is
\[
                        (1,N),\qquad (2,N-1).
\]
\end{theorem}

\noindent
For $N=2$ these coincide up to interchange. Over the rationals, the upper bound on
the sum is Eto's Proposition C.3 \cite{Eto}. Our contribution is
the equality classification. A useful consequence is the following.

\begin{corollary}\label{cor:product}
For $h\geq3$ the product $ml$ is at most $N^2/4$. In particular
three copies exclude both $(4,5)$ and $(3,6)$ and give $ml\leq16$.
The bound $16$ is attained by maps with entries in $\{0,1,-1\}$,
simultaneously over every field under consideration.
\end{corollary}
\begin{proof}
Below the line, $ml\leq(m+l)^2/4\leq N^2/4$. On the line the
product is at most $2(N-1)$, smaller than $N^2/4$ for $N\geq8$.
Section~\ref{sec:gold} constructs the claimed restriction.
\end{proof}

The geometric result, Theorem~\ref{thm:dimension}, concerns an
arbitrary invertible matrix in place of the Walsh matrix. When
$m,l\geq3$ and $m+l=N+1$, the closure of the matrices allowing
extraction has codimension $(m-2)(l-2)-1$. In particular at $N=5$
a general matrix allows $(3,3)$. The binary character table has
additional structure that is essential to Theorem~\ref{thm:main}.

\subsection{Context and distinctions}

\paragraph{Restrictions and graph states.}
In the language of relative bilinear complexity \cite{Strassen} we
have a fixed source and a family of targets. Over the complex numbers
an exact restriction of nonzero pure states can be implemented on
a successful branch of local filtering, after rescaling the maps to
contractions. Conversely a fixed successful pure product branch
supplies the four maps. See \cite{DVC,CLSW} for the local and tensor
descriptions. Neither the success probability nor a protocol that
succeeds deterministically enters the definition.

The source is the four-vertex path graph state in local bases. Indeed
the path $a',a,b,b'$ has phase
$(-1)^{x'x+xy+yy'}$. Applying the two-letter Fourier matrix to
each endpoint and summing over $x',y'$ enforces the two repeated
indices, up to an overall factor. This connects the question to
cluster and graph states \cite{BR,HEB}. The vertex-minor approach
to graph transformations \cite{DW,DHW} and the path and tree
extraction results of Zhang \cite{Zhang} concern operations on
individual qubits. Even for $h=3$ each input party here can mix
eight coordinates, and a target dimension can be five. In the
language of pairability \cite{CMP}, we fix the two requested pairs
and vary their dimensions.

\paragraph{Two independent labels.}
In tensor subrank the target carries a single common label
\cite{KMZ,DMZ,CGZ}. Here $X_{m,l}$ is the tensor of two disjoint
edges, with one free label on each edge. This is a graph tensor
in the sense of \cite{CVZgraph}, a different use of a graph from
the graph-state description of the source. At the cut $aa'\mid bb'$
the target has rank one, while at $ab\mid a'b'$ it has rank $ml$.
The analogous ranks of the source power are $N$ and $N^2$.
Neither individual cut explains the sum bound or its equality cases.
The special feature is that the matrices obtained at a repeated
index have rank at most one.

\paragraph{Finite powers.}
Asymptotic conversions permit resources to be amortized across powers
\cite{VC,CVZ}. Eto's Lemma C.1(a) turns a rational restriction into
a lower bound $2\log(ml)/h$ for a functional on the source
\cite{Eto}. For $h=3$ our ceiling for this particular bound is
$\frac83\log 2$, below $2\sqrt2\log 2$. This comparison limits
what the method can certify. It places no upper bound on the
functional itself. In particular the assisted degeneration of
\cite[Theorem C.8]{Eto} and the four-copy restriction of
\cite[Remark C.10]{Eto} address different questions.

\subsection{Guide to the results}

Three questions about the same coefficient array lead to different
answers. For the first, assume that the array is invertible and that
the sum of the requested dimensions is as large as the rank
inequality will permit. How can one recognize the restrictions?
The answer is a normal form for the maps, with a useful dual
description in terms of the inverse matrix. For the Walsh array it
leads to a proof of Theorem~\ref{thm:main} valid over small fields as
well as over $\C$. Readers concerned with the three-copy question
can proceed directly to Sections~\ref{sec:rigid}--\ref{sec:gold}.

The second question fixes the sizes and varies the array. Special
choices of the groups in the normal form can create families of
witnesses for the same input. Counting weights without taking this
into account can give the wrong dimension. We identify exactly when
this occurs for fixed supports. This also permits a comparison
between the geometric dimension and the probability of finding
a witness defined over the ground field.

The third question keeps the array fixed but decreases the requested
sum by one. We retain an unrestricted pair of local maps on one side
of the tensor. After a minimum weight test the remaining condition,
in a useful range, reduces to solving rank-one matrix equations with
a single unknown matrix. In the three-copy problem this distinguishes
the unattainable pair $(3,5)$ over $\F_3$ from the attainable pair
$(4,4)$, although the latter has larger product.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.87,every node/.style={font=\small}]
\draw[ink,thick] (0,0)--(0,2)--(2,2)--(2,0);
\foreach \a/\b/\t in {0/0/a',0/2/a,2/2/b,2/0/b'}{
 \filldraw[fill=white,draw=ink] (\a,\b) circle (.27);
 \node at (\a,\b) {$\t$};}
\node at (1,-.75) {path state};
\draw[->,thick] (2.65,1)--(5.4,1);
\node at (4,1.5) {group $h$ copies};
\node at (4,.5) {four local maps};
\draw[ink,very thick,double] (6.2,0)--(6.2,2);
\draw[ochre,very thick,double] (8.2,0)--(8.2,2);
\node[left] at (6.2,1) {$m$};
\node[right] at (8.2,1) {$l$};
\foreach \a/\b/\t in {6.2/0/a',6.2/2/a,8.2/2/b,8.2/0/b'}{
 \filldraw[fill=white,draw=ink] (\a,\b) circle (.27);
 \node at (\a,\b) {$\t$};}
\node at (7.2,-.75) {independent pairs};
\end{tikzpicture}
\caption{The horizontal edge on the left specifies a phase.
Each double edge on the right specifies an independent summation
index. The two diagrams use different tensor conventions.}
\label{fig:local}
\end{figure}

\section{What the four maps preserve}\label{sec:prelim}

\subsection{Bases, scalars and copies}

It is helpful to allow the two input alphabets to be different.
For finite nonempty sets $I,J$ and a matrix $C$ with rows in $I$
and columns in $J$, write $T_C$ for the tensor with terms
$C_{xy}\, e_x\otimes e_x\otimes e_y\otimes e_y$.
A map taking such a tensor to $X_{m,l}$ need not preserve either
pair of equal indices on individual terms. The conditions on the
four linear maps are equations after summation. For instance,
writing their entries as $A_{ix},A'_{i'x},B_{jy},B'_{j'y}$, the
complete test is
\begin{equation}\label{eq:full}
 \sum_{x\in I,\,y\in J}
 C_{xy} A_{ix}A'_{i'x} B_{jy}B'_{j'y}
       =\delta_{ii'}\delta_{jj'} .
\end{equation}
There are $m^2 l^2$ scalar tests, of which only $ml$ have nonzero
right sides. Passing directly to the latter $ml$ equations would
allow cancellations on the diagonal without ensuring the required
off-diagonal zeros.

For a nonzero scalar $\alpha$, the tensors $\alpha T_C$ and $T_C$
restrict to each other by scaling one leg. The same is true for
independent row and column permutations and nonzero rescalings of
individual rows and columns of $C$. A row permutation acts on both
copies of the row basis. A row rescaling acts on just one of them.
This last distinction avoids extracting square roots. Arbitrary row
operations need not lift in this way. For example replacing the two
rows of the binary Walsh matrix by their sum and difference gives
a diagonal matrix. The cut $ab\mid a'b'$ has rank four before the
operation and two afterwards in characteristic different from two,
so the resulting tensors cannot be equivalent under local basis changes.

\begin{proposition}\label{prop:monoid}
The attainable pairs for $C$ are closed under decreasing either
positive target dimension. If $(m,l)$ and $(m',l')$ are attainable
for $C,C'$ respectively, then $(mm',ll')$ is attainable for the
Kronecker product $C\otimes C'$. Transposition of the coefficient
matrix interchanges the two target dimensions.
\end{proposition}
\begin{proof}
Coordinate projections onto the same subset on the two legs of
a pair remove the other terms and leave every retained coefficient
equal to one. For the product, identify a basis element in each
grouped leg by its ordered pair of indices. The coefficient at
row $(x,x')$ and column $(y,y')$ is $C_{xy}C'_{x'y'}$. Taking
the tensor product of the respective maps on each leg gives
the two independent labels $(i,i')$ and $(j,j')$. Exchanging
the two pairs of legs proves the transposition assertion.
\end{proof}

For $H_h=((-1)^{x\cdot y})_{x,y\in\F_2^h}$ this gives
$H_{h+h'}=H_h\otimes H_{h'}$ in compatible orders. In particular
an obstruction derived by assuming the maps decompose across
the $h$ bits would be inadequate. To see this already with two
copies, a single copy can give at most product two by the sum bound.
Two independent choices of single-copy maps therefore have product
at most four. Example~\ref{ex:extreme} gives product six with two
copies, using a map that singles out the joint zero word.

\subsection{Exact conversion over the complex numbers}

Normalize a tensor $T$ by its Hilbert norm. For maps
$M_1,\ldots,M_4$ with $(\bigotimes_i M_i)T=S\ne0$, choose real
numbers $c_i\ge\|M_i\|_{\mathrm{op}}$ with $c_i>0$.
Then $K_i=M_i/c_i$ is a contraction. It is a possible outcome of
a local measurement since $I-K_i^*K_i$ is positive semidefinite and
has a positive square root. The joint probability of the chosen
outcomes is
\[
                 \frac{\|S\|^2}{\|T\|^2\prod_i c_i^2}>0 .
\]
The output after normalization is $S/\|S\|$. Conversely fixing
all successful outcomes along one branch of a finite protocol gives
a composition of local maps at each party. A nonzero scalar can be
absorbed on one leg. This is the particular pure-state use of
stochastic local conversion needed here.

For instance the integral maps in Section~\ref{sec:gold} send
each input basis vector to a signed coordinate vector. Each output
coordinate receives at most three input vectors, and different
coordinates have disjoint preimages. Each operator norm is at most
$\sqrt3$. The input norm is $8$ and the output norm is $4$,
giving success probability at least $1/324$. This lower estimate
is for the displayed branch, with no assertion of optimality.
In a field without an absolute value the algebraic conversion
continues to make sense independently of this interpretation.

\subsection{The sign is not removable by four basis changes}

Flattening means regarding the coordinates as a matrix by placing
some of the indices in the row and the rest in the column.
The resulting rank cannot increase under restriction because the
map is multiplication by matrices on the two sides. For arbitrary
$C$ the three partitions into two pairs give
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
cut & rank for $T_C$ & rank for $X_{m,l}$\\
\midrule
$aa'\mid bb'$ & $\rk C$ & $1$\\
$ab\mid a'b'$ & $|\supp C|$ & $ml$\\
$ab'\mid a'b$ & $|\supp C|$ & $ml$\\
\bottomrule
\end{tabular}
\end{center}
The first line follows by deleting zero rows and columns. In each
of the other lines the matrix is diagonal in the pair of labels.
A single-leg cut counts the nonzero rows or columns respectively,
since two different labels of one leg force different labels at its
partner. Thus all four maps must be surjective in any successful
extraction, independently of the matrix ranks used below.

If $C$ has no zero entries, replacing each entry by one preserves
every single-leg rank and both crossed ranks. It usually changes
the first rank. For $H_h$ that rank changes from $N$ to one.
These ranks therefore obstruct equivalence, yet all of them allow
a restriction to $X_{N,N}$ in the sense of the separate numerical
inequalities. In that particular format all four maps would have
to be invertible, which is impossible. The next section exploits
the same tension when the output dimensions are much smaller.

\subsection{Why singleton groups do not suffice}

If all retained row and column groups are singleton sets $R,S$,
then the weighted submatrix must have rank one and all its entries
must be nonzero. In the Walsh case this has a precise description.
Let $L_R$ be the span over $\F_2$ of the differences of elements
of $R$, and define $L_S$ similarly. For any $x,x'\in R$ and
$y,y'\in S$ the cross ratio is
\begin{equation}\label{eq:cross}
 \frac{H_{xy}H_{x'y'}}{H_{x'y}H_{xy'}}
                  =(-1)^{(x+x')\cdot(y+y')}.
\end{equation}
Over any field of characteristic other than two all these ratios
equal one precisely when $L_R\perp L_S$. This is equivalent to the
rank-one condition, by testing the minors through a fixed corner.
The sizes satisfy
\[
             |R|\,|S|\le 2^{\dim L_R+\dim L_S}\le N .
\]
Equality forces full cosets of complementary annihilator subspaces,
and these work after row and column rescaling. This recovers the
binary singleton obstruction in \cite[Appendix C]{Eto}. The
four-by-four construction at order eight exceeds this bound by
a factor of two. It uses actual sums rather than selecting a
submatrix.

\section{Rigidity in the sum bound}\label{sec:rigid}

For a square matrix $C$ of order $N$, write
\[
 T_C=\sum_{x,y=1}^N C_{xy}e_x\otimes e_x\otimes e_y\otimes e_y.
\]
When $C=H$, with $H_{xy}=(-1)^{x\cdot y}$ indexed by the binary
vector space $G=\F_2^h$, this is $\CZ^{\otimes h}$. The dot product
in that exponent takes values in $\F_2$. Elsewhere we use bilinear
coordinate pairings over $\K$, even when $\K=\mathbb C$.

\begin{proposition}[Normal form at equality]\label{prop:normal}
Let $C$ be invertible over any field. A restriction
$X_{m,l}\leq T_C$ implies $m+l\leq N+1$.
When $m+l=N+1$, a restriction exists if and only if there are
nonzero vectors $u_1,\ldots,u_m$ and $v_1,\ldots,v_l$ in $\K^N$,
each family having pairwise disjoint supports, such that
\begin{equation}\label{eq:block}
                     u_i^{\mathsf T}Cv_j=1\qquad(1\leq i\leq m,\ 1\leq j\leq l).
\end{equation}
The supports may omit coordinates.
\end{proposition}
\begin{proof}
We recall the rank argument of \cite[Proposition C.3]{Eto} to
identify where equality enters. Denote the images of the two copies
of $e_x$ on the first pair by $a_x,a'_x$, and similarly use
$b_y,b'_y$ on the second pair. Set
$P_x=a_x(a'_x)^{\mathsf T}$ and $Q_y=b_y(b'_y)^{\mathsf T}$.
If $P,Q$ have the vectorized matrices as columns, then
\[
 P C Q^{\mathsf T}=\operatorname{vec}(I_m)\operatorname{vec}(I_l)^{\mathsf T}.
\]
Consequently $\rk P+\rk Q\leq N+1$, by counting the dimension
lost in the kernel of $P$. Since the span of the $P_x$ contains
$I_m$, and its basis can be chosen among matrices of rank one,
$\rk P\geq m$. Likewise $\rk Q\geq l$.

At equality take a basis of $m$ nonzero $P_x$. All coefficients of
$I_m$ in this basis are nonzero, since a sum of fewer than $m$
rank-one matrices cannot have rank $m$. Absorbing these coefficients
in the first factors gives an identity $A B^{\mathsf T}=I_m$ with
$A,B$ square. Conjugation by $A^{-1}$ therefore sends the rescaled
basis to the diagonal matrix units. Every nonzero $P_x$ becomes a
multiple of one unit, since it is diagonal and has rank one.
This conjugation fixes the target identity. Apply the same argument
on the second pair. The multiples at unit $i$ form the entries of
$u_i$, and likewise for $v_j$. Comparing coefficients gives
\eqref{eq:block}.

Conversely send label $x$ in the support of $u_i$ to $e_i$ and
$u_i(x)e_i$ on the two legs. Do likewise with $v_j$, sending unused
labels to zero. This is the weighted grouping construction of
\cite[Lemma C.2]{Eto}. It works for any sizes. A table of block sums
of rank one with no zero entry also suffices, by rescaling the
vectors separately.
\end{proof}

\begin{example}[The two extreme cases]\label{ex:extreme}
For $C=H$, take $u_1=e_0$ and all singleton column vectors to
obtain $(1,N)$. For $(2,N-1)$ take
\[
 u_1=e_0,\qquad u_2=e_0-\one,\qquad v_j=e_j\quad (j\in G\setminus\{0\}).
\]
The two row supports are disjoint. The sum of each nonconstant
binary character is zero, so both row vectors give value one
against each chosen column. The construction works also at $N=2$.
\end{example}

\section{Recovering the groups under translation}\label{sec:translation}

We now exploit the Walsh matrix. Throughout this section suppose
$m+l=N+1$, $\operatorname{char}\K\ne2$ and \eqref{eq:block} holds
for $H$. For brevity write $R_i=\supp u_i$ and $S_j=\supp v_j$.
Set
\[
 U=\Span\{u_i\},\quad
 U_0=\left\{\sum_i a_i u_i:\ \sum_i a_i=0\right\},
 \qquad V=\Span\{v_j\},
\]
and define $V_0$ analogously. Orthogonal complements of these
spaces use the bilinear pairing over $\K$. No positivity or
nondegeneracy of its restriction to a subspace will be required.

For comparison, Fourier uncertainty estimates such as
\cite{Meshulam,FS} relate the support size of one function to the
support size of its transform. Here the useful datum is the entire
family of coordinate evaluations on a hyperplane. We first show how
to recover a partition from those evaluations.

\begin{lemma}\label{lem:recover}
Suppose $m\geq3$. Any coordinate permutation preserving $U_0$
permutes the sets $R_i$ and sends each $u_i$ to a scalar multiple
of the corresponding vector. The scalar is the same for all $i$.
\end{lemma}
\begin{proof}
View the coordinate at $x$ as a functional on $U_0$. It vanishes
identically exactly when $x$ is unused. On $R_i$ it is $u_i(x)$
times the coefficient functional $a_i$. For $i\ne j$, the
functionals $a_i,a_j$ on $\sum_k a_k=0$ are nonproportional.
Indeed one may set $a_i=1$, $a_j=0$ and put $-1$ at a third
index. Thus the nonzero proportionality classes recover exactly
the $R_i$.

Let a permutation $P$ induce $R_i\mapsto R_{\pi(i)}$.
For $i\ne j$, $P(u_i-u_j)$ lies in $U_0$ and has support in just
$R_{\pi(i)}\cup R_{\pi(j)}$. It is therefore a multiple of
$u_{\pi(i)}-u_{\pi(j)}$. Restrict to the first support and then the
second. The multiples for $i,j$ agree, which proves the assertion.
\end{proof}

Let $D_S$ be the binary span of all differences $y+y'$ with
$y,y'$ in a common $S_j$, and define $D_R$ by exchanging the
two families. Write $D^\circ$ for the annihilator of a binary
subspace under the binary dot product.

\begin{lemma}[From differences within groups to all differences]
\label{lem:span}
If $m\geq3$, the union of the $S_j$ lies in a single coset of $D_S$.
In particular $l>N/2$ implies $D_S=G$. If $l\geq3$, the analogous
coset conclusion holds for $D_R$.
\end{lemma}
\begin{proof}
Since $H^{\mathsf T}=H$ and $H^2=NI$, the identities
\begin{equation}\label{eq:perp}
                 H U_0=V^\perp,\qquad H V^\perp=U_0
\end{equation}
follow from \eqref{eq:block} and $\dim U_0=m-1=N-l$.
In particular this uses invertibility of $N$ in $\K$.

Take $z\in D_S^\circ$. The sign $\chi_z(y)=(-1)^{z\cdot y}$
is constant on each $S_j$, say $\epsilon_j$. Multiplication by
this sign preserves $V$ and $V^\perp$. Under $H$ it corresponds
to the permutation $P_z f(x)=f(x+z)$, so \eqref{eq:perp} shows
that $P_z$ preserves $U_0$. By Lemma~\ref{lem:recover} we have
$P_z u_i=\lambda u_{\pi(i)}$. Now compute the same pairing in
two ways:
\[
 \lambda=(P_z u_i)^{\mathsf T}H v_j
         =u_i^{\mathsf T}H(\chi_z v_j)=\epsilon_j .
\]
Consequently $\chi_z$ is constant across the whole union.
Since $1\ne-1$ in $\K$, the difference of any two used columns
belongs to $(D_S^\circ)^\circ=D_S$. A proper coset has at most
$N/2$ elements. The assertion about $D_R$ follows by transposing.
\end{proof}

\section{A two-by-two test}

The next calculation explains why binary characters are especially
restrictive. Call a pair of distinct labels $x,x'\in R_i$
\emph{balanced} if $u_i(x')/u_i(x)\in\{1,-1\}$. Use the same
definition within a column group.

\begin{lemma}\label{lem:mixed}
Take pairs $x,x'\in R_i$ and $y,y'\in S_j$ with distinct members.
Then
\[
 (x+x')\cdot(y+y')=1
 \quad\Longleftrightarrow\quad
 \text{neither pair is balanced}.
\]
\end{lemma}
\begin{proof}
Put $a=u_i(x)/u_i(x')$ and $b=v_j(y)/v_j(y')$. Thus
$e_x-a e_{x'}\in U^\perp$ and $e_y-b e_{y'}\in V^\perp$.
By \eqref{eq:perp} their pairing through $H$ is zero.
Divide by $H_{xy}$ and write
\[
 A=a\,H_{x'y}/H_{xy},\qquad B=b\,H_{xy'}/H_{xy},\qquad
 \omega=(-1)^{(x+x')\cdot(y+y')}.
\]
The equation becomes
\[
                       1-A-B+\omega AB=0.
\]
For $\omega=1$ it factors as $(1-A)(1-B)=0$, so at least one
pair is balanced. For $\omega=-1$, substituting $A=1$ gives
$-2B=0$ and substituting $A=-1$ gives $2=0$. Both are impossible.
The same argument applies to $B$. These two alternatives exhaust
the signs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The sum bound and constructions are in Section~\ref{sec:rigid}.
Assume an equality case with $3\leq m\leq l$. Since $l>N/2$,
Lemma~\ref{lem:span} gives $D_S=G$. No row pair within a group
can be balanced, for its nonzero difference would annihilate $D_S$
by Lemma~\ref{lem:mixed}.

Now every within-group row difference has the same dot products
with the generators of $D_S$. The value is zero on a balanced
column pair and one on every other column pair. Because $D_S=G$,
there is at most one nonzero within-group row difference. Thus
$\dim_{\F_2}D_R\leq1$, including the case of no such pairs.
The transposed assertion of Lemma~\ref{lem:span} puts all used
rows in one coset of size at most two. There are at least three
nonempty disjoint row groups, a contradiction.
\end{proof}

Two edge cases help locate the argument. With two row groups the
two coefficient functionals on $U_0$ are proportional. The recovery
lemma genuinely fails, as the construction of $(2,N-1)$ requires.
In characteristic two the sign matrix is all ones, and the source
power itself is $X_{N,N}$. The failure there already occurs at the
invertibility hypothesis of Proposition~\ref{prop:normal}.

\section{Three copies over the integers}\label{sec:gold}

We now give the positive part of the three-copy result. The construction
has two properties that are useful in other comparisons. First, it
never needs a division. Second, the signs within both families are
essential to the displayed calculation. A single term selected in each
block could not suffice, as the singleton bound shows.

\subsection{A signed partition of the eight labels}

Index the words by $0,\ldots,7$ using their binary expansions in the
same order on both sides. Distinguish the index $0$ from a zero
coefficient by writing an entry $+x$ or $-x$ for a label with its
weight. Use the following two partitions independently:
\begin{equation}\label{eq:groups}
\begin{array}{ccll}
\toprule
\text{group} &&\text{row labels}&\text{column labels}\\
\midrule
1&&+0,\ +2,\ +4 & -7\\
2&&+1,\ +3,\ -5 & +4,\ +5,\ +6\\
3&&-6 & +3\\
4&&+7 & +0,\ -1,\ +2\\
\bottomrule
\end{array}
\end{equation}
The table lists all eight labels exactly once on each side. On leg
$a$ send $e_x$ to the row group vector, and on $a'$ to that vector
times its sign. Use the analogous prescription on $b,b'$ with the
column groups. Thus the four maps are specified without any
reference to a scalar extension.

\begin{proposition}\label{prop:integral}
The maps in \eqref{eq:groups} give $X_{4,4}$ from $\CZ^{\otimes3}$
over $\Z$. Consequently they work after base change to every field.
\end{proposition}
\begin{proof}
Sum the Walsh rows in the indicated signed groups. The intermediate
table, indexed by the four row groups and the eight original columns,
is
\begin{equation}\label{eq:table}
 D=
 \begin{pmatrix}
 3&3&1&1&1&1&-1&-1\\
 1&-1&-1&1&3&-3&1&-1\\
 -1&-1&1&1&1&1&-1&-1\\
 1&-1&-1&1&-1&1&1&-1
 \end{pmatrix}.
\end{equation}
For instance the second row at $y$ is
$(-1)^{y_0}(1+(-1)^{y_1}-(-1)^{y_2})$, with $y_0$ the least
significant bit. Denote a column by $D_y$. Direct addition gives
\[
       -D_7=D_4+D_5+D_6=D_3=D_0-D_1+D_2=\one .
\]
The result is the all-ones table. All off-diagonal entries in the
four-index output vanish term by term, since each label is sent to
the same index on its two legs. This proves \eqref{eq:full} over
the integers.
\end{proof}

\subsection{How to obtain the weights}

Here is a second derivation that keeps the arithmetic visible.
Split the rows into the four even labels and the four odd labels.
Take the two last labels $6,7$ as singleton groups. To make their
signed rows agree on a column $y$ with no cancellation, one must
have
\[
                       -(-1)^{6\cdot y}=(-1)^{7\cdot y}.
\]
Thus singleton columns must be odd. Choose $3,7$.
The three even labels that remain have characters $1,-1,1$
at $3$ and $1,-1,-1$ at $7$, so weights all one give respectively
$1,-1$. The remaining odd labels $1,3,5$ give $-1,1,-1$ at $3$
and $-1,1,1$ at $7$. To get $1,-1$, subtract the last label and
give weight one to the first two.

For the column calculation it helps to look at differences from
row four of $D$. The differences of rows one through three,
divided by two as integer vectors, are
\[
 \begin{pmatrix}
 1&2&1&0&1&0&-1&0\\
 0&0&0&0&2&-2&0&0\\
 -1&0&1&0&1&0&-1&0
 \end{pmatrix}.
\]
To use column $4$ in a remaining group, the middle row suggests
adding $5$ with the same weight. The first and last rows then
allow $6$ with that weight. Columns $0,1,2$ admit the relation
with coefficients $1,-1,1$. Both relations give one on row four.
The division by two in this derivation is only a way to find
the integer certificate. Proposition~\ref{prop:integral} verifies it
before any reduction of coefficients.

\subsection{An alternative with smaller supports}

The weights in \eqref{eq:groups} use groups of size three.
Allowing a quadratic element gives a different construction with
all groups of size at most two. It illustrates a distinction between
minimizing the largest support and maximizing the product.

Write a three-bit word as $(s,x)$ with $x\in\F_2^2$. Choose
\[
 A=\begin{pmatrix}0&1\\1&1\end{pmatrix}
 \quad\text{over }\F_2,\qquad A^2+A+I=0,\quad A^3=I .
\]
Group rows and columns into pairs indexed by $x,y\in\F_2^2$
as follows. The entries in parentheses after each label are its
weights.
\[
\begin{array}{c|cc}
 &\text{first label}&\text{second label}\\ \hline
 \text{row group }x &(0,x)\ (1)&(1,Ax)\ (u_x)\\
 \text{column group }y &(0,y)\ (1)&(1,A^{-\mathsf T}y)\ (v_y)
\end{array}
\]
Here $u_x,v_y$ denote scalars only in this section. A zero weight
omits the corresponding label. Take
\[
 t^2+t=1,\qquad u_0=0,\qquad v_0=-(1+t)/t,
 \qquad u_x=t\ (x\ne0),\quad v_y=t\ (y\ne0).
\]
Both $t$ and $1+t$ are nonzero. Writing $\chi_y(x)=(-1)^{x\cdot y}$,
the four terms in a block sum to
\begin{equation}\label{eq:gold}
 (1-u_xv_y)\chi_y(x)+u_x\chi_y(Ax)+v_y\chi_y(A^2x).
\end{equation}
Indeed the last of the four sign entries, on two second labels,
is $-\chi_y(x)$, and $A^{-1}=A^2$. When $x,y$ are both nonzero,
the three characters displayed in \eqref{eq:gold} sum to $-1$
because $x,Ax,A^2x$ run over the nonzero two-bit words. All three
coefficients are $t$. Direct substitution for the other entries gives
the following table, constant on the indicated classes:
\[
\begin{array}{c|rr}
        &y=0 & y\ne0\\ \hline
 x=0    &-1/t &1/t\\
 x\ne0  &t &-t
\end{array}
\]
It has rank one and no zero entry. The last step of the proof of
Proposition~\ref{prop:normal} gives $X_{4,4}$. 
Here the formula for the two-element groups is valid whenever two
is invertible and the indicated root exists. Over $\Q$ the root is
absent, but Proposition~\ref{prop:integral} attains the same product
using larger groups. A search restricted to the two-element pattern
can therefore obscure solutions of the original problem.

\subsection{All three-copy pairs except one comparison}

\begin{corollary}\label{cor:frontier}
Over every field of characteristic different from two, the maximal
attainable products for one, two and three copies are $2,6,16$,
respectively. For three copies the attainable pairs contain the
downward closure of
\[
                 (1,8),\qquad(2,7),\qquad(4,4)
\]
and their transposes. The only additional possibilities are $(3,5)$
and $(5,3)$, which stand or fall together.
\end{corollary}
\begin{proof}
The equality cases give the first two products. The sum bound
excludes larger products in these formats. For three copies combine
Corollary~\ref{cor:product} and Proposition~\ref{prop:integral}.
Sort the target dimensions in increasing order. At minimum three,
the sum is at most eight, leaving at most five on the other side.
At minimum four only the balanced possibility remains. Smaller
minima are covered by Example~\ref{ex:extreme}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.72cm,y=.57cm]
\draw[->] (.45,.4)--(8.95,.4) node[right] {$m$};
\draw[->] (.45,.4)--(.45,8.95) node[above] {$l$};
\foreach \x in {1,...,8}{
 \node[below,font=\small] at (\x,.35) {\x};
 \node[left,font=\small] at (.4,\x) {\x};}
\draw[gray,dashed] (.7,8.3)--(8.3,.7);
\foreach \x/\y in {1/8,2/7,3/4,4/4,5/2,6/2,7/2,8/1}{
 \foreach \j in {1,...,\y}{\fill[ink] (\x,\j) circle (2.2pt);}}
\foreach \x/\y in {3/5,5/3}{\draw[ochre,thick] (\x,\y) circle (3pt);}
\foreach \x/\y in {3/6,4/5,5/4,6/3}{
 \draw[thick] (\x-.1,\y-.12)--(\x+.1,\y+.12);
 \draw[thick] (\x-.1,\y+.12)--(\x+.1,\y-.12);}
\end{tikzpicture}
\caption{Three copies. Filled points are attained integrally.
Crosses on the sum boundary are impossible in characteristic
different from two. Open circles represent a single issue up to
transposition. Section~\ref{sec:ternary} excludes these points
over the field with three elements.}
\end{figure}

\section{The inverse matrix and the two extreme splits}\label{sec:inverse}

The argument with translations used two properties of the Walsh
matrix. Its inverse is a multiple of itself, and a large supply of
diagonal symmetries become permutations under conjugation. The
first property can be dispensed with by working directly with the
inverse transpose. This gives a second way to search for the
boundary and separates the two extreme cases from the rest.

\subsection{A dual test with prescribed column weights}

Let $C$ be invertible, $m+l=N+1$, and fix disjoint nonempty
column supports with weights $v_1,\ldots,v_l$. As before, write
$V=\Span\{v_j\}$ and put
\[
       W=C^{-\mathsf T}V^\perp,\qquad
       f(z)=z\trp C v_1 .
\]
Here $\dim W=m-1$. Every vector in $W$ pairs to zero with each
$Cv_j$. If a row solution exists, the differences of its members
span exactly $W$. This makes the following reconstruction possible.

\begin{proposition}\label{prop:dual}
Suppose $m\ge3$. Restrict each of the $N$ coordinate functionals to
$W$, discard the zero functionals and group proportional nonzero
functionals together. The following procedure decides whether the
fixed column weights admit normalized row weights.
\begin{enumerate}
\item Require exactly $m$ classes. For each class $R_i$ choose
a representative coordinate $r_i$. Construct $w_i$ supported
on $R_i$ with $w_i(r_i)=1$ and
$z(x)=w_i(x)z(r_i)$ for every $z\in W$, $x\in R_i$.
\item Form the $m$ by $l$ matrix $B_{ij}=w_i\trp C v_j$.
Require each row of $B$ to be constant and nonzero.
\end{enumerate}
If both tests pass, the solution is unique up to ordering and is
$u_i=w_i/f(w_i)$.
\end{proposition}
\begin{proof}
For necessity, the differences of disjointly supported $u_i$ are
linearly independent when taken relative to $u_m$. They belong
to $W$ by the defining equalities, hence span it. The argument in
Lemma~\ref{lem:recover} identifies the groups as the proportionality
classes. Within a group, the ratio of coordinate evaluations is
exactly the ratio of the two nonzero entries of $u_i$. Thus each
$w_i$ is its normalized representative. This proves the second
test and uniqueness. Conversely the second test alone makes the
given formula a solution once the disjoint vectors are constructed.
\end{proof}

All calculations in this procedure use linear equations, comparisons
and division by tested nonzero scalars. For example, to group the
coordinates take an $N$ by $(m-1)$ basis matrix for $W$. Normalize
each nonzero row by its first nonzero entry, retaining that entry
for the later reconstruction. Identical normalized rows are precisely
the required classes. Even pairwise comparison of all rows takes
only $O(N^3)$ field operations. Computing all the $B_{ij}$
by ordinary matrix multiplication fits the same bound.

\begin{corollary}\label{cor:enumeration}
Over a finite field of order $q$, equality with $m\ge3$ can be
decided with at most
\[
             O\!\left(N^3(1+l(q-1))^N\right)
\]
field operations, up to polynomial bookkeeping for the index sets.
One may exchange $m$ and $l$ if both are at least three.
\end{corollary}
\begin{proof}
For each column label choose omission or a group and one of $q-1$
weights. Discard choices leaving an empty group. Apply
Proposition~\ref{prop:dual} and use Proposition~\ref{prop:normal}
to see that the enumeration covers all restrictions.
\end{proof}

This is an exponential bound. Its point is that it enumerates weights
on only one side, although the original data are four matrices.
When $m=2$, every nonzero functional on $W$ is proportional, so
the same reconstruction cannot determine the partition. The next
calculation describes exactly the remaining choices.

\subsection{A criterion for two against all but one}

Let $m=2$ and $l=N-1$. Take a nonzero vector $w$ spanning $W$.
For a subset $R$ of the input rows write $w|_R$ for the vector
obtained by setting coordinates outside $R$ to zero. A split with
row difference equal to $w$ must take the form
\[
       \widetilde u_1=w|_R,\qquad
       \widetilde u_2=-w|_{R^c}.
\]
This is because a coordinate can occur in at most one of the two
vectors. At a zero coordinate of $w$ neither vector can be nonzero.
The two displayed vectors pair equally with each $Cv_j$ but these
common values can depend on $j$.

\begin{proposition}\label{prop:two}
For fixed column \emph{lines} $\K v_j$, a two-row solution exists
precisely when there is a subset $R$ such that
\[
                     (w|_R)\trp C v_j\ne0
                          \qquad\text{for every }j .
\]
If the actual column vectors are fixed and all block sums are
required to be one, the values must in addition be independent of $j$.
\end{proposition}
\begin{proof}
Given a solution its row difference is a nonzero multiple of $w$,
so scaling both rows by the same factor puts them in the displayed
form. Conversely if every pairing is nonzero then both parts of
the split are nonzero. Divide each column by its common pairing.
For fixed columns divide the rows instead by the single common
value. This also proves the distinction between lines and vectors.
\end{proof}

There are just two types of supports for $N-1$ column groups.
Either all groups are singletons and a column is omitted, or one
group has two labels and all other groups are singletons. In the
first case, with omitted label $y$, take $w=C^{-\mathsf T}e_y$.
In the second, if the weights of the double at $y,z$ are
$\alpha,\beta$, use
\[
                 w=C^{-\mathsf T}(\beta e_y-\alpha e_z).
\]
Both formulas follow by writing the annihilator in the input
coordinates before applying the inverse transpose.

\begin{example}[A dense matrix need not have a dense inverse]
For any invertible matrix with all entries nonzero and $N\ge2$,
choose a column $y$ to omit and any $x$ with
$(C^{-\mathsf T}e_y)_x\ne0$. Such an $x$ exists by invertibility.
Then $R=\{x\}$ satisfies Proposition~\ref{prop:two}. This proves
the extreme case without any pattern hypothesis on the inverse.
For comparison $C=I_N$ has no full-support row. It can yield
$X_{m,l}$ only if $ml\le N$ by the crossed flattening, and every
such pair is obtained by assigning $ml$ distinct diagonal labels
to the $ml$ pairs of output indices. Thus even the extreme case
changes if the support of $C$ changes.
\end{example}

\subsection{Counting witnesses for an omitted Walsh column}

For the Walsh array, take the omitted column to be zero.
Translation of columns and a compensating row sign reduce any
other omission to this one. We may choose $w=\one$.
Proposition~\ref{prop:two} becomes a Fourier condition on a set:
\begin{equation}\label{eq:bias}
                 \sum_{x\in R}(-1)^{x\cdot y}\ne0
                               \qquad (y\ne0).
\end{equation}
In characteristic zero every set of odd cardinality satisfies
\eqref{eq:bias}. This supplies $2^{N-1}$ ordered choices of the
first support, since toggling a fixed element interchanges odd and
even cardinalities. Complementation identifies exactly two such
choices when row order is forgotten. These are distinct support
partitions with the omission fixed. We are not taking a quotient
by automorphisms of the cube.

Odd cardinality by itself does not suffice in every odd
characteristic. If $N\ge8$ take three distinct points of a
hyperplane $y^\perp$. The sum in \eqref{eq:bias} is three there.
The singleton construction avoids this difficulty. Conversely,
in characteristic zero even cardinality need not obstruct all
Fourier coefficients. For $h=4$ take
\[
             R=\{x\in\F_2^4:x_1x_2+x_3x_4=1\}.
\]
For bits $a,b$ the direct sum over two bits is
\[
 \sum_{u,v\in\F_2}(-1)^{uv+au+bv}=2(-1)^{ab},
\]
as summation over $v$ enforces $u=b$. The transform of
$(-1)^{x_1x_2+x_3x_4}$ therefore has values $\pm4$. At zero
the value is four, so $|R|=6$. For nonzero frequencies the
transform of its indicator is $\pm2$. Thus this even set works
over every field of characteristic different from two. Pairing
more coordinates in the same way supplies examples in every even
dimension at least four.

\subsection{A rectangular version with a rank defect}

The same rank argument applies without invertibility, but the
notion of a boundary changes. Suppose $C$ has $p$ rows, $q$
columns and rank $r$. Take $P,Q$ as in
Proposition~\ref{prop:normal}, with ranks $a,b$. The image of
$Q\trp$ loses at most $q-r$ dimensions under $C$ and at most
$p-a$ more under $P$. Thus
\begin{equation}\label{eq:rect}
     m+l\le a+b\le p+q-r+1 .
\end{equation}
Every equality case at the outer bound still has $a=m,b=l$,
so the normal form applies with rectangular supports.

Here is a sharper description of the equalities used in this
estimate. For disjointly supported weights, assemble the columns
into matrices $U,V$ of sizes $p$ by $m$ and $q$ by $l$. Let
$L=\operatorname{im} V$ and $K=\ker U\trp$. The rank of the
block sum matrix is exactly
\[
       l-\dim(L\cap\ker C)-\dim(CL\cap K).
\]
If $m+l=p+q-r+1$, this rank is one exactly when
\begin{equation}\label{eq:sandwich}
                         \ker C\subseteq L,\qquad K\subseteq CL.
\end{equation}
The first intersection must attain dimension $q-r$ and the second
$p-m$. These bounds are independent, so both are necessary.
They are also sufficient by the rank formula. To obtain a
restriction one checks in addition that no row or column of
$U\trp CV$ vanishes. A rank-one matrix with no zero row or
column has every entry nonzero.

For example, if $r=1$ and $C=xy\trp$ with both factors of full
support, the bound permits $(p,q)$ and simple rescaling attains
it. On the other hand a zero row immediately prevents $m=p$ by
the single-leg rank. This explains why a low matrix rank can help
an extraction while a loss of active labels can hurt it.

\section{How exceptional is equality?}\label{sec:general}

The normal form also gives a geometric answer for matrices without a
specified pattern. In this section $\K$ is algebraically closed,
with arbitrary characteristic. Dimensions and closures are Zariski
dimensions and closures. For $m+l=N+1$, set
\[
  \mathcal E_{m,l}=\{C\in\mathrm{GL}_N(\K): X_{m,l}\leq T_C\}.
\]
The approach of counting parameters and checking a differential
is related to generic subrank arguments \cite{DMZ}. The parameter
space here consists of weights on two partitions. It is smaller
than the space of all local maps.

\begin{theorem}\label{thm:dimension}
For $m,l\geq3$ the codimension of
$\overline{\mathcal E_{m,l}}$ in $\mathrm{GL}_N$ is
\[
             (m-1)(l-1)-(N-1)=(m-2)(l-2)-1 .
\]
For $\min(m,l)\leq2$ the locus contains a dense open set.
\end{theorem}

\begin{proof}
First take $m,l\geq3$. Assign each input row to one of $m$ groups
and each column to one of $l$ groups, all nonempty. Zero weights
allow us to assign unused labels arbitrarily. In each group choose
one pivot with nonzero weight, normalizing that weight to one.
This changes the desired block matrix from the all-ones matrix
$J$ to a rank-one matrix with all entries nonzero, an equivalent
condition. There are finitely many assignments and pivot choices.

For fixed choices let $U$ be the $N$ by $m$ matrix with columns
the row weight vectors, and $V$ the corresponding $N$ by $l$
matrix. After reordering, their pivot rows are identity blocks.
There are
\[
              (N-m)+(N-l)=N-1
\]
free weights. For fixed weights, the map $C\mapsto U^{\mathsf T}CV$
on all matrices is a surjection to the space of $m$ by $l$ matrices.
In fact the pivot rectangle of $C$ enters additively with coefficient
one. Replacing that rectangle by the block matrix
$B=U^{\mathsf T}CV$ is thus an invertible polynomial change of
variables jointly with the weights. The rank-one matrices with
nonzero entries have dimension $m+l-1$, since their first row and
column determine them. The incidence space of weights and matrices
therefore has dimension
\begin{equation}\label{eq:dim}
        N^2+(N-1)-(m-1)(l-1)
\end{equation}
before imposing invertibility. Its projection to matrices has
dimension at most this. Proposition~\ref{prop:normal} gives the
same upper bound for the full locus.

We exhibit one chart on which projection attains this bound.
Write $a=m-1,\ b=l-1$. In an $a$ by $b$ rectangle choose one
cell in each column and one in each row, with the two lists
disjoint. For instance take the column choices in row one except
that column one uses row two. For the row choices take column one
in every row except row two, which uses column two. Denote the
choices by $(i_j,j)$ and $(i,j_i)$ respectively.

Use the first $m$ rows and first $l$ columns of $C$ as pivots.
Assign extra row $m+j$ to group $i_j$ and extra column $l+i$ to
group $j_i$. Set the nonpivot weights to zero and take
\[
 C_*=\begin{pmatrix}J_{m,l}&E\\ F&0\end{pmatrix},
 \qquad E=\begin{pmatrix}I_a\\ 0\end{pmatrix},\qquad
 F=\begin{pmatrix}I_b&0\end{pmatrix},
\]
where $J_{m,l}$ is all ones. The bottom equations in a kernel
vector kill the first $b$ entries. Row $m$ kills the remaining
pivot entry, and then $E$ kills the rest. Thus $C_*$ is invertible.

At $B=J_{m,l}$ the normal coordinates for the rank-one condition
on a variation $D$ are
\[
                  D_{ij}-D_{i l}-D_{m j}+D_{m l},
          \qquad i\leq a,\quad j\leq b .
\]
These are the linearizations of the minors using the last row
and column. With $C_*$ held fixed, varying the weight of extra
row $m+j$ gives exactly the matrix unit at $(i_j,j)$. Varying
the weight of extra column $l+i$ gives the unit at $(i,j_i)$.
Their normal coordinates are independent by the disjoint choices.
Consequently no nonzero tangent vector to the incidence space
projects to zero.

For clarity, the chart is smooth by the explicit change of
variables above. A full-rank differential at this point gives
the asserted lower bound on image dimension in every characteristic.
Indeed select as many output coordinates as the chart dimension
with independent differentials. Their centered expansions in local
parameters have independent linear terms. Substitution into the
lowest nonzero homogeneous part of any putative polynomial relation
would give a nonzero polynomial, a contradiction. This proves
\eqref{eq:dim} for the image closure as well.

If $m=1$, a full-support row of $C$ suffices. If $m=2$, fix a
row $x$ and omit a column $y$. Suppose $C_{xj}\ne0$ for all
$j\ne y$ and $w=C^{-\mathsf T}e_y$ has $w_x\ne0$.
Use $u_1=e_x$ and $u_2=e_x-w/w_x$. They have disjoint supports
and give the same nonzero values on all retained columns. Here
$N\geq2$, so $u_2$ is nonzero. These conditions hold on a dense
open set. Transposition treats the other cases.
\end{proof}

\begin{example}
For $N=5$ the rectangle of normal coordinates is two by two.
The four weights cover its four entries, so the $(3,3)$ locus
is dense and contains a dense open set by constructibility.
For $N=8$ the codimensions are three for $(3,6)$ and five for
$(4,5)$. Positive codimension alone would say nothing about the
particular Walsh matrix. Even exclusion from the actual locus
does not establish exclusion from its closure.
\end{example}

\section{The dimension for every choice of supports}\label{sec:fixed}

Theorem~\ref{thm:dimension} uses one favorable choice of groups.
We now determine which other charts attain its dimension. This
gives more information than the dimension of the union. It also
explains when counting witnesses can overestimate the number of
matrices admitting a restriction.

Keep $a=m-1$, $b=l-1$ with $a,b\ge2$ and $N=a+b+1$.
Fix pairwise disjoint nonempty row supports $R_1,\ldots,R_m$
and column supports $S_1,\ldots,S_l$. They need not exhaust
the labels. Write
\[
 r_i=|R_i|-1,\quad s_j=|S_j|-1,\qquad
 r=\sum_i r_i\le b,\quad s=\sum_j s_j\le a .
\]
Require every weight on its specified support to be nonzero. Let
$\E(R,S)$ denote the subset of $\GL_N$ obtained by this rule.
Call the pattern \emph{concentrated on both sides} if $r=b$,
$s=a$ and all $r$ extra rows belong to one row group while all
$s$ extra columns belong to one column group. This names a condition
on the two lists of sizes alone. In particular no patterns omitting
a label are counted in this case.

\begin{theorem}\label{thm:support}
Over an algebraically closed field the closure of $\E(R,S)$
is irreducible. Its codimension in $\GL_N$ is
\begin{equation}\label{eq:fixed}
              ab-r-s+\delta,\qquad
 \delta=\begin{cases}
 1 & \text{if concentrated on both sides},\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
In the first case the closure is also the closure of the invertible
matrices whose singleton-by-singleton block has rank one and no
zero entry.
\end{theorem}

The proof separates the linear question about the differential
from the question about the dimension of the image. This matters
in small characteristic, where a rank upper bound on the
differential by itself need not give an upper bound on image dimension.

\subsection{Selecting independent directions}

We recall the linear form of Rado's independent transversal theorem
\cite{Rado}, with its short proof to specify the version used.

\begin{lemma}\label{lem:rado}
Given subspaces $L_1,\ldots,L_d$ of a vector space over a field,
there are independent vectors $z_i\in L_i$ if and only if
\[
               \dim\sum_{i\in I}L_i\ge |I|
                  \quad\text{for every }I\subseteq\{1,\ldots,d\}.
\]
Repeated subspaces are permitted.
\end{lemma}
\begin{proof}
Necessity follows by restricting an independent list. For
sufficiency use induction, with the empty and single-member lists
immediate. If a nonempty proper sublist is tight, solve it by
induction. Its chosen vectors span the sum for that sublist. In
the quotient by this sum the remaining subspaces satisfy the
inequalities by applying the original condition to unions with
the tight sublist. Choose their representatives by induction and
lift them. In the absence of a tight nonempty proper sublist,
choose any nonzero vector in the last space and quotient by its
line. All nonempty sublists of the first $d-1$ spaces had slack
at least one. They still satisfy the hypothesis, so induction
finishes the construction.
\end{proof}

At the all-ones matrix define $A=\K^m/\K\one$,
$B=\K^l/\K\one$. Write $\bar e_i$ and $\bar f_j$ for the
images of the two coordinate bases. The linear map
\[
       \K^m\otimes\K^l\longrightarrow A\otimes B
\]
has kernel $\one\otimes\K^l+\K^m\otimes\one$, the tangent space
to nonzero rank-one matrices at the all-ones point. One can see
this directly by differentiating the product of the two factors.
The kernel has dimension $m+l-1$, the dimension of the rank-one
locus in the open chart of nonzero entries. Normal coordinates in
the proof of Theorem~\ref{thm:dimension} are coordinates in this
quotient.

A weight on an extra row assigned to group $i$ has normal derivative
in $\bar e_i\otimes B$. A weight on an extra column assigned to group
$j$ has normal derivative in $A\otimes\bar f_j$. For the moment
allow the directions in these subspaces to be chosen freely. We
will realize them by actual entries of an invertible matrix below.

\begin{lemma}\label{lem:directions}
Take $r_i$ copies of $\bar e_i\otimes B$ and $s_j$ copies of
$A\otimes\bar f_j$. The maximum number of independent representatives
of distinct copies is $r+s-\delta$.
\end{lemma}
\begin{proof}
For a sublist involving $i_0$ distinct row groups and $j_0$ distinct
column groups, put $u=\min(i_0,a)$, $v=\min(j_0,b)$.
Any $a$ of the $\bar e_i$ are independent and similarly for $B$.
The sum of the selected spaces thus has dimension
\begin{equation}\label{eq:sumdim}
                      ub+va-uv.
\end{equation}
Indeed, if the selected factors span $A'$ and $B'$, the intersection
of $A'\otimes B$ and $A\otimes B'$ equals $A'\otimes B'$ by
extending bases. When exactly one side is present the dimension is
at least $b$ or $a$, respectively, enough even for all representatives
of that side. For $u,v\ge1$ expression \eqref{eq:sumdim} is
nondecreasing in each argument. At $(1,1)$ it equals $a+b-1$.
At $(2,1)$ and $(1,2)$ it is at least $a+b$ since $a,b\ge2$.
Hence only a sublist containing all $a+b$ representatives and using
a single group on each side can violate the lemma's inequalities.
This is exactly the exceptional case. There the dimension bound
loses one, and deleting one representative restores all inequalities.
Apply Lemma~\ref{lem:rado}.
\end{proof}

\subsection{Realizing the directions simultaneously}

After moving the pivots first as before, take
\[
                   C=\begin{pmatrix}J&E\\ F&G\end{pmatrix}
\]
at zero extra weights. Here $E$ has $a$ columns and $F$ has
$b$ rows. Under projection to $A$ and $B$ their respective
column and row lists must be bases. This condition is sufficient
for $C$ to be invertible. To see it, write a kernel vector
as $(x,y)$ with $x\in\K^l$, $y\in\K^a$. Projecting
$Jx+Ey=0$ to $A$ gives $y=0$, and then $\one\trp x=0$.
The bottom equations give $Fx=0$, which forces $x=0$ since
the rows of $F$ together with $\one\trp$ form a basis.

The conditions on $E,F$ are open and nonempty. In their full affine
parameter space the independence of the $r+s-\delta$ chosen
directions is a second open nonempty condition. Indeed every
extra row of $F$ and every extra column of $E$ can independently
take any lift of its prescribed vector, and Lemma~\ref{lem:directions}
provides the independent choices. Coordinates corresponding to unused
labels are free. The two opens intersect because affine space is
irreducible. This argument uses that the ground field is algebraically
closed. The next section addresses finite fields separately.

\begin{proof}[Proof of Theorem~\ref{thm:support}]
Normalize one pivot per group. The incidence space allowing zero
extra weights is an open subset of an affine space of dimension
\[
                        d=N^2-ab+r+s .
\]
For this description one can choose freely all entries outside the
pivot rectangle, the $r+s$ weights, and the rank-one block in the
form $\rho\sigma\trp$ with $\sigma_1=1$ and all entries of the two
vectors nonzero. Subtracting the contributions of the extra weights
from the desired block determines every entry of the pivot rectangle
polynomially. Invertibility is open and holds at a point with zero
extra weights by the construction above. Requiring the extra weights
to be nonzero removes only coordinate hyperplanes from this irreducible
space. The restricted incidence space is nonempty, dense and
irreducible. Its image has the same closure as before the removal,
and that closure is irreducible.

In the kernel of the projection differential the matrix is fixed,
and the rank-one block is determined by the weights. At the point
constructed above the normal derivatives have rank $r+s-\delta$.
The kernel therefore has dimension at most $\delta$. By the
linear-term argument of Theorem~\ref{thm:dimension} the image
dimension is at least $d-\delta$. This gives equality when
$\delta=0$.

For $\delta=1$ all groups except one on either side are singletons.
The $a$ by $b$ submatrix of the singleton intersections must itself
have rank one with nonzero entries. The closure of this condition
has codimension $(a-1)(b-1)=ab-a-b+1$ in matrix space. Indeed
an $a$ by $b$ rank-one matrix with all entries nonzero has $a+b-1$
free parameters, and all remaining matrix entries are free. This
closure is irreducible and meets $\GL_N$ by the incidence
construction. Its dimension in $\GL_N$ is $d-1$. The lower bound
already proved forces equality of the two irreducible closures.
\end{proof}

\subsection{Reading the exceptional fiber directly}

There is also a direct reason for the lost parameter in the special
case. Normalize the singleton block to all ones by rescaling singleton
weights. The large row group has $b+1$ coordinates. Its pairings
with the $b$ singleton columns must each be one. Generically these
are $b$ independent linear conditions. The solutions form an
affine line, as do the solutions on the column side with $a+1$
coordinates. Independence holds on a dense open set because the
two rectangular arrays involved can be prescribed arbitrarily.
Write the two lines as $u_0+xu_1$ and $v_0+yv_1$. The final
block requires
\[
             (u_0+xu_1)\trp D(v_0+yv_1)=1
\]
on the remaining rectangle $D$. Generically the coefficient of
$xy$ is nonzero. The equation then determines $y$ rationally
from all but at most one value of $x$. Since $D$ is a free
rectangle and $u_0,u_1$ and $v_0,v_1$ are each independent,
the four coefficients of the bilinear expression can be prescribed
arbitrarily. In particular the dependence can be genuinely fractional
linear. This calculation describes where a one-dimensional family
of weights survives even after the row and column rescalings have
been removed.

\begin{example}[Three by three at order five]
Here $a=b=2$. A side using every label has group sizes $(3,1,1)$
or $(2,2,1)$ up to permutation. With $(3,1,1)$ on both sides a
chosen two-by-two singleton minor must vanish. With $(2,2,1)$
on either side and full use on the other, the image is dense.
Omitting one label on either side costs at least one dimension.
Thus the mere number of free weights is insufficient even for
the smallest interior boundary format.
\end{example}

\begin{example}[Four by five at order eight]
Now $a=3,b=4$. The smallest codimension is $12-4-3=5$.
Sizes $(5,1,1,1)$ and $(4,1,1,1,1)$ give codimension six.
Shifting one extra row to another row group restores codimension
five. Holding the column sizes fixed and omitting one of the
five rows instead also gives codimension six, this time without
a positive-dimensional generic fiber.
\end{example}

\section{How often a boundary restriction exists over a finite field}
\label{sec:counts}

When the entries of an invertible matrix are sampled uniformly,
the preceding geometry predicts how unlikely a fixed split should
be. There are two issues in turning that prediction into a
probability statement. A geometric solution might have no rational
weights. And a single successful matrix might have many rational
witnesses. We work with the weight parameters themselves to handle
both issues.

Keep the dimensions $m,l\ge3$, $a=m-1,b=l-1$ and $N=a+b+1$
fixed. Let $q$ tend to infinity over all prime powers, and write
$g_j=|\GL_j(\F_q)|$. All constants in this section may depend on
the dimensions. The matrix is uniform in $\GL_N(\F_q)$.
A witness consists of an ordered choice of the supports and
one nonzero vector on each of them up to separate nonzero scalar
multiples. It is successful if the block sum matrix has rank one
and all entries nonzero. These are witnesses for restrictions over
the ground field.

\subsection{Counting marked inputs}

\begin{lemma}\label{lem:marked}
For any fixed two lists of nonzero disjointly supported vectors,
the probability of success is
\begin{equation}\label{eq:marked}
                  \frac{(q-1)^N g_a g_b\, q^{ab+a+b}}{g_N}.
\end{equation}
\end{lemma}
\begin{proof}
Extend the columns of the two weight matrices to bases. Multiplication
by the two corresponding changes of basis preserves uniformity on
the general linear group. We need its top left $m$ by $l$ rectangle
to be of rank one without a zero entry. The number of choices for
this rectangle is $(q-1)^{m+l-1}$, since the factors can be normalized
by setting the first coordinate of one of them to one.

Each such rectangle is equivalent by invertible row and column
operations to a matrix with a single one in the first position.
These operations extend to bijections on the completions. With
block sizes $1,a,b$ for rows and $1,b,a$ for columns, write a
completion as
\[
                  \begin{pmatrix}
                    1&0&u\\
                    0&0&A\\
                    v&B&D
                   \end{pmatrix}.
\]
It is invertible exactly when $A$ and $B$ are invertible. This
follows by clearing $v$ and exchanging the last two column blocks.
There are $g_a g_b$ choices for the two invertible matrices and
$q^{a+b+ab}$ choices for $u,v,D$. Dividing by $g_N$ proves
the formula.
\end{proof}

For fixed exact supports with $r+s$ extra labels the number of
normalized weight choices is $(q-1)^{r+s}$. Linearity of expectation
and \eqref{eq:marked} give the exact expected number of successful
witnesses for that pattern. Since
\[
        g_j=q^{j^2}\prod_{\nu=1}^j(1-q^{-\nu}),
\]
the expectation is
\begin{equation}\label{eq:first}
                      q^{-ab+r+s}(1+O(q^{-1})).
\end{equation}
In the exceptional pattern this overcounts the probability by a
factor of order $q$. The next estimate quantifies the effect in
all cases.

\subsection{A lower estimate from a nonzero minor}

We record an elementary counting device for polynomial maps.
For the root count we use the affine B\'ezout inequality in the
form which bounds the sum of degrees of irreducible components
of an intersection, including isolated points \cite{Heintz}.
The polynomial zero bound used below is the usual one from
polynomial identity testing \cite{Schwartz}.

\begin{lemma}\label{lem:countmap}
Let $\phi:\F_q^d\to\F_q^n$ have polynomial coordinates of degree
at most $D\ge1$. Restrict the inputs to $g\ne0$, where $g$ is a
nonzero polynomial of degree at most $E$. Suppose a $k$ by $k$
minor of the formal Jacobian is a nonzero polynomial. If
$q>2(E+kD)$, the restricted image has size at least
$q^k/(2D^k)$.
\end{lemma}
\begin{proof}
The product of the minor and $g$ is a nonzero polynomial of degree
at most $E+kD$. Such a polynomial in $d$ variables vanishes at
most $(E+kD)q^{d-1}$ times on $\F_q^d$. For completeness, expand
in the last variable, with leading exponent $e$. Where the leading
coefficient is nonzero there are at most $e$ roots. By induction
the coefficient can vanish on at most $(E+kD-e)q^{d-2}$ assignments
of the first $d-1$ variables. Allowing all $q$ last coordinates
there proves the bound, starting from the univariate case.

Thus more than half the inputs have both factors nonzero. Fix the
$d-k$ coordinates outside the chosen columns of the minor so that
at least $q^k/2$ inputs remain good. Retain only the $k$ chosen
output coordinates. For a fixed output each good preimage is an
isolated geometric point of the $k$ fiber equations in $k$
variables. Indeed their Jacobian there is invertible, so the
Zariski tangent space is zero. Equivalently the equations generate
the maximal ideal modulo its square and hence generate it in
the local ring by Nakayama's lemma. The affine B\'ezout bound
gives at most $D^k$ such points, even if other parts of the fiber
have positive dimension. Division proves the claim.
\end{proof}

\begin{theorem}\label{thm:prob}
With fixed exact supports as in Theorem~\ref{thm:support}, the
probability of a ground-field solution with those supports is
\[
                    \Theta_{m,l}\big(q^{-ab+r+s-\delta}\big).
\]
The probability of any restriction to $X_{m,l}$ is
\[
                    \Theta_{m,l}\big(q^{\,1-(m-2)(l-2)}\big).
\]
\end{theorem}
\begin{proof}
For $\delta=0$, the first moment \eqref{eq:first} bounds the
probability from above. For $\delta=1$, impose the rank-one
condition on the $a$ by $b$ singleton rectangle. Its at most
$(q-1)^{a+b-1}$ nonvanishing rank-one choices give a probability
of order at most $q^{-(a-1)(b-1)}$ by filling all other entries
freely and dividing by $g_N$. This is the desired extra factor
of $q^{-1}$.

For the lower bound use the polynomial chart from
Theorem~\ref{thm:support}. There are $d=N^2-ab+r+s$ parameters.
Outside the pivot rectangle the matrix entries are free variables.
Inside, an entry is a product of two target factors minus the
contributions from nonpivot positions. A contribution is at most
cubic, being a matrix entry times at most two weights. Thus we
may use $D=3$. The excluded locus is the zero set of the
determinant times all the weights and target factors required to
be nonzero. Its degree is at most $3N+r+s+N$. The polynomial
is nonzero over every characteristic by the invertible example
and the integral domain property.

The differential calculation over the algebraic closure shows that
a minor of size $k=d-\delta$ is a nonzero formal polynomial over
$\F_q$. Which minor works may depend on the characteristic.
Its degree bound does not. Apply Lemma~\ref{lem:countmap} and
divide by $g_N$. This gives the lower estimate with constants
independent of the prime.

Finally sum the upper estimates over the finitely many ordered
patterns. To see sharpness it suffices to keep one full pattern
with $\delta=0$, for example that used at $C_*$ in
Theorem~\ref{thm:dimension}. Proposition~\ref{prop:normal} ensures
that allowing arbitrary maps adds no further matrices.
\end{proof}

\paragraph{Interpretation at order eight.}
For $X_{4,5}$ the probability is of order $q^{-5}$. Restricting
the search to a single large group and singleton groups on both
sides changes it to order $q^{-6}$. For $X_{3,6}$ the corresponding
exponents are three and four. The Walsh matrix fails both tests
identically, independently of these limiting probabilities.

\paragraph{A variant without predetermined supports.}
Let $\left\{\begin{smallmatrix}k\\ t\end{smallmatrix}\right\}$
denote a Stirling number of the second kind. The number of
ordered families of $m$ disjoint nonempty supports with normalized
weights in $\F_q^N$ is
\[
 W_m=\sum_{k=m}^N\binom Nk\,m!\,
       \left\{\begin{matrix}k\\ m\end{matrix}\right\}(q-1)^{k-m}.
\]
Indeed first choose the used labels, then partition and order
them, then fix one weight in each support to one. The expected
total number of witnesses over all ordered patterns is exactly
$W_mW_l$ times \eqref{eq:marked}. This formula counts repeated
certificates for the same restriction problem. It does not assume
independence of their success events.

\section{One step below equality}\label{sec:slack}

Suppose that $C$ is invertible and
\[
                            m+l=N .
\]
There is no general reason for both pairs of legs to obey the
normal form. We use instead an exact one-sided reduction. In this
section we keep track of the order of the two sides. For a
nonsymmetric coefficient matrix, exchanging them requires transposing
the matrix as well.

\subsection{One pair can always be grouped}

\begin{proposition}\label{prop:oneside}
A restriction to $X_{m,l}$ exists if and only if the following
condition holds for $(C,m,l)$ or for $(C\trp,l,m)$. There are
$m$ disjointly supported nonzero row weights $u_i$ and $N$ matrices
$Q_y$ of size $l$ by $l$ and rank at most one satisfying
\begin{equation}\label{eq:system}
          \sum_y A_{iy} Q_y=I_l \quad (i=1,\ldots,m),
          \qquad A_{iy}=u_i\trp C e_y .
\end{equation}
\end{proposition}
\begin{proof}
With the notation of Proposition~\ref{prop:normal} put
$\alpha=\rk P-m$ and $\beta=\rk Q-l$. They are nonnegative
integers with $\alpha+\beta\le1$. If $\alpha=0$, use the
conjugation on the first pair alone. Each $P_x$ becomes a scalar
multiple of one diagonal unit or vanishes. Reading the coefficient
of that unit gives exactly \eqref{eq:system}. Otherwise $\beta=0$
and the same argument works after transposition.

Conversely every matrix of rank at most one has a factorization
$b_y(b'_y)\trp$ over the original field. For a nonzero matrix take
a nonzero column and express all other columns as multiples of it.
For a zero matrix take both vectors zero. These column choices
give the two remaining local maps. The row weights give the first
pair of maps as in Proposition~\ref{prop:normal}. The equations
ensure that the output is the full target.
\end{proof}

The argument also describes a useful hierarchy for smaller target
sums. If $m+l=N+1-d$, then one span has excess at most
$\lfloor d/2\rfloor$. In particular the reduction to a grouped
side uses exactly the integrality that is available for $d=1$.
We will only use the displayed matrix condition when it has been
justified or stipulated.

\subsection{A relative minimum distance}

For a full row rank matrix $A$ of size $m$ by $N$, write
\[
  \mathcal L=\{t\trp A:t\in\K^m\},\qquad
  \mathcal L_0=\{t\trp A:t\trp\one=0\}.
\]
Full row rank holds in \eqref{eq:system} because the weights
are disjoint and $C$ is invertible. Define the weight of a vector
to be the number of nonzero coordinates. The quantity
\begin{equation}\label{eq:distance}
 \mu(A)=\min_{t\trp\one=1}\wt(t\trp A)
       =\min_{f\in\mathcal L\setminus\mathcal L_0}\wt(f)
\end{equation}
is the first relative Hamming weight of this nested pair of
linear codes. For the terminology and a different algebraic
approach to relative weights see \cite{Relative}. The second
equality follows by multiplication by a nonzero scalar.
The ambient field need not be finite.

\begin{lemma}\label{lem:min}
If \eqref{eq:system} is solvable then $\mu(A)\ge l$. Moreover
\begin{equation}\label{eq:hyperplane}
 \mu(A)=N-\max\big\{|Z|:\ \one\notin
                 \Span\{A_y:y\in Z\}\big\},
\end{equation}
where $A_y$ denotes a column of $A$. In particular this minimum
is invariant under extending the coefficient field while keeping
$A$ fixed.
\end{lemma}
\begin{proof}
Sum the matrix equations with coefficients $t_i$. If $t\trp\one=1$,
then $I_l$ is the sum of at most $\wt(t\trp A)$ matrices of rank
at most one. This proves the inequality. A set $Z$ can be
annihilated by a linear functional taking value one on $\one$
exactly when $\one$ is outside the span indicated in
\eqref{eq:hyperplane}. To construct the functional, extend a
basis of the span first by $\one$ and then to a full basis.
The membership test is a matrix rank comparison and is stable
under extension.
\end{proof}

\begin{corollary}\label{cor:small}
For $m+l=N$, a surviving candidate has
$\mu(A)\in\{l,l+1\}$. At a minimum word of weight $l$, the
columns on its zero set have rank $m-1$.
\end{corollary}
\begin{proof}
Choose $m$ independent columns. Express $\one$ in this basis
and remove any column with nonzero coefficient in the expression.
The remaining $m-1$ columns span a subspace missing $\one$,
so $\mu(A)\le N-m+1$. If a largest zero set spans dimension
less than $m-1$, in the quotient by its span there are two
independent columns. At least one spans a line missing the image of
$\one$. Adding this column enlarges the zero set, a contradiction.
\end{proof}

For fixed row weights, failure of the distance test rules out
every pair of maps on the other side, even after extension of
scalars. Searching only weights from the prime field is a separate
restriction. A negative result of such a search does not in general
descend or ascend to other fields.

\subsection{A subspace criterion without a weight assumption}

The following alternative is useful also at $\mu(A)=l+1$.
For $f\in\K^N$ write $D_f=\diag(f)$. For a subspace
$L\subseteq\K^N$ let
\[
                  \mathcal L_0 L=\sum_{f\in\mathcal L_0}D_f L .
\]
This is the span of the entrywise products. Let $a$ be one row of
$A$, so that $\mathcal L=\mathcal L_0+\K a$.

\begin{proposition}\label{prop:subspace}
Equation \eqref{eq:system} has a solution if and only if some
$l$-dimensional subspace $L$ satisfies
\begin{equation}\label{eq:direct}
         \dim D_a L=l,\qquad D_a L\cap\mathcal L_0 L=0 .
\end{equation}
The choice of row $a$ does not affect the criterion.
\end{proposition}
\begin{proof}
Factor $Q_y=b_y(b'_y)\trp$ and place the $b_y$ in the columns of
a matrix $B$ and the $(b'_y)\trp$ in the rows of $R$.
Then $B D_a R=I_l$ and $B D_f R=0$ for $f\in\mathcal L_0$.
The image of $R$ has dimension $l$, and $B$ annihilates
$\mathcal L_0 L$ while acting injectively on $D_a L$. This proves
necessity. Conversely take any isomorphism $R:\K^l\to L$,
define $B$ on the direct sum to be the inverse of $D_aR$ on
the first summand and zero on the second, and extend linearly.
Each row of $A$ differs from $a$ by a vector of $\mathcal L_0$,
so these maps satisfy every equation. The same reasoning works
for any choice of row.
\end{proof}

As a finite procedure over $\F_q$, one may enumerate reduced
echelon bases of $L$ and apply two rank tests. This enumerates
\[
                \prod_{i=0}^{l-1}\frac{q^N-q^i}{q^l-q^i}
\]
subspaces. Indeed the numerator counts ordered independent lists,
and the denominator counts ordered bases in each subspace. This
bound can be expensive even on eight coordinates. The next two
sections give ways to avoid it in important cases.

\section{When the subspace criterion splits into pairs}\label{sec:pairing}

The quotient of the column space $\K^m$ by $\K\one$ detects
which labels disappear in every row difference. It also partitions
the other labels into classes that can sometimes be tested
separately. We give a complete criterion when a dimension inequality
in that quotient is tight. In this section $A$ can be any array
in \eqref{eq:system}. We do not require $m+l=N$.

\subsection{Separate the scalar columns}

Delete all zero columns of $A$, recording their positions if
maps on the original source will be required. Call a remaining
column \emph{scalar} if it belongs to $\K\one$, and denote their
number by $p$. Let $A'$ consist of the other $n$ columns and put
$k=\max(0,l-p)$. A solution in size zero is understood to be
vacuous.

\begin{lemma}\label{lem:scalar}
The system for $A$ in size $l$ is solvable if and only if that
for $A'$ is solvable in size $k$.
\end{lemma}
\begin{proof}
The scalar columns together contribute the same matrix $D$ to
each equation, and $\rk D\le p$. Hence the active columns have
common output $I_l-D$ of rank at least $k$. For any matrix of
rank at least $k$ there are row and column maps taking it to
$I_k$. Applying these two maps to every active summand proves
necessity. In the reverse direction put the active solution on
the first $k$ coordinates, with zeros elsewhere. Use distinct
scalar columns on the remaining coordinates, assigning each the
corresponding diagonal unit divided by the nonzero scalar of that
column. Extra labels can have the zero matrix.
\end{proof}

Write $\bar A_y$ for the image of column $y$ in
$\K^m/\K\one$. Partition the active labels by proportionality of
these nonzero images. For each class $S$ choose a vector $b_S$
representing its common projective direction. There are unique
scalars $\lambda_y\ne0$ and $\mu_y$ with
\[
                 A_y=\lambda_y b_S+\mu_y\one,\qquad
                 r_y=\mu_y/\lambda_y\quad(y\in S).
\]
The choice of $b_S$ changes the $r_y$ in that class by a common
invertible affine transformation. Thus the multiplicities of equal
values within each class depend only on $A$. Equivalently, within
the class two values agree precisely if the original columns are
proportional.

\begin{theorem}\label{thm:paired}
Solvability requires $n\ge 2k$. If $n=2k$, the following are
equivalent:
\begin{enumerate}
\item There is a solution over some extension of $\K$.
\item Every class $S$ has even cardinality, and no single value
of $r_y$ occurs more than $|S|/2$ times in it.
\item There is a solution over $\K$ using scalar labels singly and
active labels in disjoint pairs, with all matrices diagonal.
\end{enumerate}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:scalar}. The case $k=0$ is immediate, so
assume $k>0$. To prove necessity we may work over an infinite
extension field containing the proposed solution. Linear dependence
of two columns, before or after projection, is unchanged by this
extension. Let $L$ be as in Proposition~\ref{prop:subspace} for the
active system. Denote its row-difference space by $\mathcal D$.
No active coordinate vanishes identically on $\mathcal D$.
Thus we may choose $f\in\mathcal D$ having every coordinate nonzero
by avoiding finitely many proper hyperplanes. Then
\[
                    k=\dim D_f L\le\dim\mathcal D L\le n-k .
\]
This proves the dimension inequality. At equality
$\mathcal D L=D_f L$. In particular
\[
                      D_{g/f}L\subseteq L\qquad(g\in\mathcal D),
\]
where division is entrywise.

The simultaneous coordinate classes of this family of diagonal
operators are precisely the $S$ above. In fact $g_y$ is evaluation
of a linear functional annihilating $\one$ on $A_y$. Two coordinates
have equal normalized values for every such functional exactly
when $\bar A_y/f_y$ agree. A generic choice of $g$ makes $g/f$
distinct across these finitely many classes. To see that $L$
splits across them, write $\theta_S$ for these distinct values
and apply the polynomial
\[
             \prod_{T\ne S}
             \frac{D_{g/f}-\theta_T I}{\theta_S-\theta_T}
\]
to $L$. This is the coordinate projection onto class $S$.
Consequently $L=\bigoplus_S L_S$, where
$L_S=L\cap\K^S$.

Take a row $a$ of $A'$. The direct sum
$D_aL\oplus D_fL=\K^n$ now splits into coordinate sums as well.
Multiplying by $D_f^{-1}$ and restricting to $S$ gives
\[
                  D_{a/f}L_S\oplus L_S=\K^S .
\]
Both summands have dimension $\dim L_S$ since $D_a$ is injective
on $L$. It follows that $|S|=2\dim L_S$. On $S$, $a_y/f_y$
is an affine function of $r_y$ with nonzero linear coefficient:
the numerator divided by $\lambda_y$ is $(b_S)_i+r_y$ for the
chosen row $i$, and $f_y/\lambda_y$ is a fixed nonzero scalar.
Any coordinate eigenspace of dimension greater than $|S|/2$
would meet $L_S$ nontrivially. A nonzero vector in the intersection
either violates injectivity or yields a nonzero element common to
the two summands. This proves the multiplicity condition.

For sufficiency in a class of size $2d$ order the labels so that
equal $r$-values occur consecutively. Pair position $i$ with
$i+d$ for $1\le i\le d$. Equal values cannot occur at both
positions since each run has length at most $d$. For each pair
$y,z$ use
\begin{equation}\label{eq:twoextract}
       \frac{\lambda_y^{-1} A_y-\lambda_z^{-1} A_z}
                     {r_y-r_z}=\one .
\end{equation}
Place the two coefficients on a common diagonal unit, with a
different unit for each pair. This realizes $I_k$ on the active
columns. Lemma~\ref{lem:scalar} supplies the remaining units.
All the operations take place over $\K$.
\end{proof}

The proof uses a diagonal family forced by dimension equality.
There is a related use of commuting operators to constrain tensor
rank in \cite{LM,Koiran}. Here diagonality is available at the
outset, and equality forces invariance of the chosen subspace.
The ability to work over an infinite extension in the necessity
argument causes no finite-field difficulty because the converse
constructs maps directly over the given field.

\subsection{Examples and a necessary count}

\begin{example}[A distance test that does not suffice]
Take $m=3$, $l=2$ and choose $b_1,b_2,b_3,b_4$ in $\K^3$ with
pairwise distinct projected directions modulo $\K\one$.
Over the rationals a concrete choice of columns is
\[
                  A_y=(1,y,y^2)\trp,\qquad y=2,3,4,5 .
\]
Modulo constants the ratio of the last difference to the middle
difference is $(y^2-1)/(y-1)=y+1$. Thus the four classes are
singletons. Every nonzero row combination is evaluation of a
polynomial of degree at most two, so it has at least two nonzero
coordinates. In particular $\mu(A)\ge2$. Yet Theorem~\ref{thm:paired}
rules out a solution over every extension of $\Q$. The obstruction
here concerns a fixed row choice.
\end{example}

\begin{example}[A pair construction without a field-size condition]
Let $b_1,b_2$ be independent modulo $\K\one$. Take the four
columns
\[
                  b_1,\ b_1+\one,\ b_2,\ b_2+\one .
\]
Each class is a pair with distinct values. Subtracting the first
column from the second and the third from the fourth provides a
solution in size two over any field. Replacing the last two columns
by two identical copies of $b_2$ keeps both class sizes even but
violates the multiplicity test.
\end{example}

If the original matrix $A$ has $z$ zero columns, then $n=N-z-p$.
For $p<l$ the necessary inequality is
\[
                           p-z\ge 2l-N .
\]
At $N=m+l$ the right hand side is $l-m$. Thus for a grouped
three-dimensional side facing a five-dimensional target at order
eight there must be at least two scalar columns. A zero column
costs one more scalar column. This conclusion uses arbitrary
matrices on the second side. In the balanced case at $N=8$ with
no scalar or zero columns, Theorem~\ref{thm:paired} tests the full
second side by pairing four pairs of columns.

\subsection{A restriction on covers by singleton labels}

For the Walsh matrix the scalar columns constrain the row supports
even when $n>2k$. Suppose $Y$ is a nonempty set of scalar labels.
Choose $y_0\in Y$ and replace $u_i(x)$ by
$(-1)^{x\cdot y_0}u_i(x)$, translating the column indices at
the same time. Thus we may assume $0\in Y$ and every row sum
equals the same nonzero number. Rescale by its reciprocal.

\begin{proposition}\label{prop:scalarspace}
If $Y$ contains a binary linear subspace $L$ of dimension $d$,
then $m\le2^{h-d}$. More precisely every coset of $L^\circ$ with
nonzero total row weight for one row group meets every row group.
\end{proposition}
\begin{proof}
For $y\in L$ the Walsh value of the weighted row $u_i$ depends
only on the total weights on the cosets of $L^\circ$. The Walsh
transform on $G/L^\circ$ is invertible since $2^d\ne0$ in the
field. Equality of these values for all the rows therefore forces
equality of their total weights on each coset. At least one such
total is nonzero because the row sums are one. The disjointness
of supports then puts $m$ different labels in a coset of size
$2^{h-d}$.
\end{proof}

For example, three disjoint rows on eight labels cannot give
a scalar column at each of four points of an affine plane.
This statement allows all other columns to behave arbitrarily.
It illustrates why counting scalar labels loses some information.
Their locations in the cube can matter as much as their number.

\section{Translates of the rank-one matrices}\label{sec:line}

Assume $m+l=N$, $A$ has row rank $m$ and $\mu(A)=l$.
We give an exact decision test for the remaining maps in
\eqref{eq:system}. It involves only linear equations, Hamming
distances and solutions to a linear system in two scalars.
In particular in this case existence descends along arbitrary
extensions of the ground field for the fixed row weights.

\subsection{Eliminating the pivot columns}

Choose $t\trp\one=1$ attaining the minimum and write
$B=\{y_1,\ldots,y_l\}$ for its nonzero coordinates on $A$.
Normalize each column in $B$ by dividing by $t\trp A_y$ and
multiply the corresponding $Q_y$ by the same scalar
$t\trp A_y$. Use $A$ henceforth for the normalized array.
The sum of the matrices at the $l$ pivot columns is now $I_l$.
Factoring the summands, as in Proposition~\ref{prop:normal}, shows
that they are all nonzero of rank one and become the $l$ diagonal
matrix units $E_{jj}$ in some basis. The basis change is a
conjugation of the whole system and preserves the target.

Write $C_0$ for the complement of $B$ in the column index set.
There is no conflict with the coefficient matrix $C$. We have
$|C_0|=m$, and Corollary~\ref{cor:small} shows that $A_{C_0}$
has rank $m-1$. The remaining equations have diagonal right sides:
\[
     \sum_{y\in C_0}A_{iy}Q_y
          =\diag(1-A_{i y_1},\ldots,1-A_{i y_l}) .
\]
Row reduce the scalar augmented matrix
\begin{equation}\label{eq:augment}
                   [\,A_{C_0}\mid J_{m,l}-A_B\,] .
\end{equation}
There is no consistency obstruction here because $t\trp$ spans
the left kernel on the first block and kills the second block.
With one free label $f\in C_0$, write $Y=Q_f$. Each pivot of
the first block yields
\begin{equation}\label{eq:line}
                     Q_y=\diag(d_y)-c_yY .
\end{equation}
Thus if $c_y=0$ we must check that $d_y$ has at most one nonzero
entry. For $c_y\ne0$, divide by $-c_y$. Together with the test
on $Y$ itself this gives a finite set
\[
                 \mathcal V=\{0\}\cup\{d_y/c_y:c_y\ne0\}
                      \ \subset\ \K^l
\]
and the single problem
\begin{equation}\label{eq:translations}
             \rk(Y-\diag(v))\le1\qquad(v\in\mathcal V).
\end{equation}
For each accepted $Y$ the formulas reconstruct the entire list
of matrices. The reduction was by equivalences, so a rejection
with one minimizing $t$ is conclusive. We do not need to check
all minimizing words.

\subsection{Translated rank-one conditions}

Write $d_H$ for Hamming distance. The following lemma applies to
arbitrary nonempty finite sets of vectors. The point zero is
unnecessary for its statement, although in our application it
enforces the rank condition on the free matrix.

\begin{theorem}\label{thm:translations}
There exists a solution of \eqref{eq:translations} if and only if
at least one of the following alternatives holds.
\begin{enumerate}
\item There is a vector $z\in\K^l$ with $d_H(z,v)\le1$ for every
$v\in\mathcal V$.
\item There are two coordinates $i,j$ such that the vectors are
constant outside them and the linear equations
\begin{equation}\label{eq:hyperbola}
 X(v_j-w_j)+Y_0(v_i-w_i)=v_i v_j-w_i w_j
                \qquad(v\in\mathcal V)
\end{equation}
have a solution $X,Y_0\in\K$. Here $w$ is any fixed member of
$\mathcal V$.
\end{enumerate}
In the absence of the first alternative, the two coordinates in
the second can be taken to be the differences of any two vectors
at distance two. In particular, no two vectors may be at distance
greater than two in a successful instance.
\end{theorem}
\begin{proof}
If $z$ exists take $Y=\diag(z)$. In the second alternative
equation \eqref{eq:hyperbola} says that
$(X-v_i)(Y_0-v_j)$ has one common value $c$. Use the block
\[
                         \begin{pmatrix}X&1\\ c&Y_0\end{pmatrix}
\]
at $i,j$, the common diagonal entries elsewhere, and zero on
the remaining off-diagonal positions. Subtracting any $\diag(v)$
leaves only a two-by-two block of determinant zero. This proves
sufficiency even in characteristic two.

Conversely the difference of two matrices of rank at most one
has rank at most two. Since the difference here is diagonal,
every pair of vectors is at distance at most two. If the largest
distance is less than two then any member serves as $z$.
Otherwise choose $v,w$ differing on $i,j$. The difference
$\diag(w-v)$ has both column space and row space equal to the
corresponding coordinate plane. Each is contained in the sum
of the respective spaces of $Y-\diag(v)$ and $Y-\diag(w)$.
That sum has dimension at most two, hence equality holds.
In particular these two matrices vanish outside the principal
two-by-two block. Thus the off-diagonal part of $Y$ is supported
on the block, and the outside diagonal agrees with $w$.

If $Y$ is diagonal we are in the first alternative. Otherwise a
nonzero off-diagonal entry survives in the block after subtraction
of every $\diag(v')$. A nonzero outside diagonal entry would add
one to its rank since the matrix is block diagonal. Thus every
$v'$ agrees off $i,j$. Write the two diagonal entries of $Y$
there as $X,Y_0$. The two off-diagonal entries have a fixed
product. The vanishing determinants give \eqref{eq:hyperbola}
after subtracting the equation for $w$.
\end{proof}

\begin{corollary}\label{cor:descent}
For a fixed array $A$ with $\mu(A)=l$ and $m+l=N$, a solution
over an extension field implies one over the ground field.
After finding a minimizing word, decision and construction require
only polynomially many field operations in $N$.
\end{corollary}
\begin{proof}
If two entries differ in two coordinates, any common center of
radius one has to agree with both elsewhere and take its two
values from opposite corners of their rectangle. There are only
two candidates, both rational over the original field. If no
such pair exists and all distances are at most one, use the first
member. The other alternative is a linear system over the given
field. Its consistency is unchanged by field extension and the
displayed block supplies a solution. All preceding rank tests,
normalizations and factorizations can be done over the same
field. By \eqref{eq:hyperplane} one can choose a minimizing word
there, even if a different word was used over the extension.
\end{proof}

\subsection{Two tests that cannot be combined into a single distance bound}

Take the three vectors $(0,0),(1,1),(2,2)$ over $\Q$.
They have pairwise distance two, but no common center of radius
one. In \eqref{eq:hyperbola} the last two vectors would force
$X+Y_0=1$ and $2X+2Y_0=4$. Thus the rank-one problem fails.
The example uses only two coordinates, and additional common
coordinates do not affect it.

For a positive example use the vectors $(0,0),(1,1),(2,3)$
over $\Q$. Again no diagonal choice suffices. The equations are
$X+Y_0=1$ and $3X+2Y_0=6$, so $X=4$, $Y_0=-3$.
The matrix
\[
                          \begin{pmatrix}4&1\\-12&-3\end{pmatrix}
\]
has rank one and remains of rank one upon subtracting either of
the two other diagonal matrices. Thus it is important to retain
the off-diagonal freedom in the elimination.

\paragraph{Where a field extension could still help.}
Corollary~\ref{cor:descent} fixes the first pair of maps in
normal form. Its proof cannot ensure that those weights descend
from an extension. Also, if $\mu(A)=l+1$ the minimizing support
has one more term than the size of an identity decomposition into
a basis of rank-one matrices. There is then no justification for
the conjugation used at the start of this section. The independent
subspace criterion of Proposition~\ref{prop:subspace} still applies.

\section{Complete three-copy classification over the ternary field}
\label{sec:ternary}

We now settle the open circles of the three-copy diagram over
$\F_3$. The proof uses a finite check. We give its reductions,
loop bounds, intermediate totals and examples in detail. The largest
normalization step involves only eight columns. The separate result
on the maximum product over arbitrary fields needs none of this
calculation.

\begin{theorem}\label{thm:F3}
Over $\F_3$ the maximal pairs in coordinatewise order for three
copies of $\CZ$ are
\[
                   (1,8),\ (2,7),\ (4,4),\ (7,2),\ (8,1).
\]
In particular $X_{3,5}$ is not a restriction over $\F_3$.
\end{theorem}

\subsection{Which cases have to be checked?}

In view of Corollary~\ref{cor:frontier} and the symmetry of $H_3$,
only $(3,5)$ needs a decision. Since $3+5=8$, one of the two sides
can be grouped by Proposition~\ref{prop:oneside}. We must test both
choices of grouped side. Write $m$ for the number of groups and
$l=8-m$ for the unknown matrix size. For $m=3$ it is possible
a priori that the five-dimensional output uses a six-dimensional
matrix span. For $m=5$ the remaining span could have dimension four.
Restricting both sides to groups at this stage would leave a gap.

The input labels are the integers from $0$ through $7$, viewed
as three-bit words. A candidate consists of disjoint nonempty
supports $R_1,\ldots,R_m$ and one weight in $\{1,-1\}$ for
every used label. Unused labels have weight zero. The coefficient
array is
\begin{equation}\label{eq:ternarray}
             A_{iy}=\sum_{x\in R_i}w(x)(-1)^{x\cdot y}
                  \quad\text{in }\F_3 .
\end{equation}
We may reorder the groups since each right side in the matrix
system is the same. We may negate all weights simultaneously, using
the opposite sign for all the $Q_y$. We may also permute labels by
any affine automorphism of the binary cube. In fact
\[
            (-1)^{(Lx+d)\cdot y}
                  =(-1)^{d\cdot y}(-1)^{x\cdot L\trp y}
\]
for $L\in\GL_3(\F_2)$. The column permutation and sign rescalings
are absorbed in the unrestricted $Q_y$. This action preserves the
weight at the transported row. We do not quotient by independent
group scalings, which would in general change the right sides.

\subsection{Enumerating supports without missing omissions}

Append a ninth symbol $*$ and partition the nine symbols into
$m+1$ nonempty unlabelled classes. The class containing $*$,
after removing $*$, is exactly the unused set. In particular
$\{*\}$ represents use of every label. Delete that class and sort
the others by increasing mask
\[
                          b(R)=\sum_{x\in R}2^x .
\]
This convention, in which label zero is the low bit, is used
throughout the check.

The following recursion fixes the order of the representatives
in the tables below. To generate partitions of $n$ symbols into
$k$ nonempty classes, first generate those of $n-1$ into $k-1$
and append the new singleton. Then generate those of $n-1$ into
$k$ and adjoin the last symbol to each existing class in turn.
Start with the empty partition of zero symbols into zero classes
and use no other empty instances. Class order in this recursion is
order of first appearance. The cases are disjoint by inspection of
the last symbol, so induction gives every partition exactly once.

Maintain a set of masks already covered. For a new support tuple
not in this set, retain it and insert the images of that tuple
under all affine permutations, resorting the masks after each
permutation. The ordered images of the three basis vectors of
the linear part can be chosen in $7\cdot6\cdot4$ ways. The first
must be nonzero, the second distinct and nonzero, and the third
outside their four-element span. There are eight translations,
giving $1344$ permutations. Hence this step only removes equivalent
support tuples. For each retained tuple with $b$ used labels,
set the weight of its smallest used label equal to one. Run
through all $2^{b-1}$ lists of remaining signs. These include a
representative for every possible weighting, even when a
permutation of supports changes which label is smallest.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrr@{\qquad}rr@{}}
\toprule
&\multicolumn{2}{c}{$m=3$}&\multicolumn{2}{c}{$m=5$}\\
used labels & patterns & sign lists & patterns & sign lists\\
\midrule
3&1&4&0&0\\
4&2&16&0&0\\
5&4&64&1&16\\
6&8&256&2&64\\
7&7&448&4&256\\
8&8&1024&7&896\\
\midrule
total&30&1812&14&1232\\
\bottomrule
\end{tabular}
\caption{Counts after removing affine duplicates of supports
and one simultaneous sign. No further symmetry is used on signs.}
\label{tab:supports}
\end{table}

\subsection{The numerical tests}

For each array in \eqref{eq:ternarray} enumerate the $3^{m-1}$
vectors $t$ with coordinate sum one, in lexicographic order for
$0,1,2$. Compute the supports of $t\trp A$ and retain the first
of minimum size, in increasing label order. The histogram is
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$m$ & $\mu=1$ & $\mu=2$ & $\mu=3$ & $\mu=4$ & $\mu=5$ & total\\
\midrule
3&176&360&264&940&72&1812\\
5&472&608&152&0&0&1232\\
\bottomrule
\end{tabular}
\end{center}
No candidate has $\mu>l$. Those with $\mu<l$ fail
Lemma~\ref{lem:min}. For $\mu=l$ normalize the selected columns
as in Section~\ref{sec:line}. In $\F_3$ a nonzero element is
its own inverse, so the multiplier at $y$ is just $t\trp A_y$.
The support of the minimizing word is unaffected. Sort the
complementary column labels increasingly and row reduce
\eqref{eq:augment}, taking the first nonzero available pivot
in each column and skipping columns without one.

Here are the three rejection tests in order. Stop at the first
applicable test.
\begin{enumerate}
\item A row in \eqref{eq:line} has $c_y=0$ and at least two
nonzero diagonal entries. The matrix there is fixed and has
rank greater than one.
\item Two vectors in $\mathcal V$ differ in more than two
coordinates. The difference of the corresponding matrices cannot
have rank at most two.
\item Take a pair at distance two and use the two differing
coordinates $i,j$. In the remaining instances every vector agrees
outside these coordinates. For each of the nine choices of $X,Y_0$
in $\F_3$ evaluate
\[
                       (X-v_i)(Y_0-v_j)
                        \qquad(v\in\mathcal V).
\]
The values are never constant. A diagonal solution is included
in this test because it would give constant zero.
\end{enumerate}
In particular the last step checks the exceptional two-coordinate
possibility as well as the diagonal possibility. If the maximum
distance had been at most one, a common diagonal center would have
existed. No such case occurs.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}clrrrr@{}}
\toprule
$m$ & masks of the groups & reached & fixed & distance & determinant\\
\midrule
3 & $7,56,128$ &48&16&32&0\\
3 & $21,42,128$ &24&0&24&0\\
\midrule
5 & $8,23,32,64,128$ &40&0&8&32\\
5 & $7,24,32,64,128$ &40&0&16&24\\
5 & $5,18,40,64,128$ &40&16&24&0\\
5 & $7,8,32,64,128$ &32&0&8&24\\
\midrule
& total&224&32&112&80\\
\bottomrule
\end{tabular}
\caption{All support patterns reaching the matrix stage.
Entries in the last three columns count the first applicable
rejection. Masks are written in decimal.}
\label{tab:tern}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:F3}]
The enumeration preceding Table~\ref{tab:supports} covers both
orientations in Proposition~\ref{prop:oneside}. The finite test of
\eqref{eq:ternarray} and \eqref{eq:augment}, with the pivot order
above, gives Table~\ref{tab:tern}. Every one of the
$72+152$ systems reaching elimination is excluded by a necessary
condition of Section~\ref{sec:line}. Thus $(3,5)$ and its transpose
are both impossible. All positive assertions follow from the
integral maps and coordinate projections.
\end{proof}

\subsection{Two instances worked through elimination}

For the first surviving support tuple $(7,56,128)$ take signs
$+,+,+,+,+,-,+$ on labels $0,1,2,3,4,5,7$ in order. The omitted
label is $6$. The first minimizing $t$ is $(0,2,2)\trp$ and
$B=(0,2,3,5,7)$. After pivot normalization the array is
\[
 \begin{pmatrix}
 0&1&2&1&0&2&1&1\\
 1&1&1&0&1&0&2&1\\
 1&2&1&2&2&2&1&1
 \end{pmatrix}.
\]
The complementary labels are $1,4,6$. The nonzero rows after
reduction are
\[
 \left(\begin{array}{ccc|ccccc}
 1&0&1&1&2&0&2&0\\
 0&1&1&2&1&1&2&0
 \end{array}\right).
\]
The first translate already differs from zero in three coordinates,
so no choice of $Q_6$ works.

For a case needing the last test take masks $(8,23,32,64,128)$
and all signs positive except at label $7$. The first minimizer
is $(0,1,0,1,2)\trp$, and $B=(1,6,7)$. The normalized array is
\[
 \begin{pmatrix}
 1&1&2&1&1&2&1&1\\
 1&1&2&0&2&0&0&1\\
 1&1&1&2&2&1&1&1\\
 1&2&2&2&2&2&2&1\\
 2&2&1&2&1&2&1&1
 \end{pmatrix}.
\]
The nonzero reduced rows, with free label $5$, are
\[
 \left(\begin{array}{ccccc|ccc}
 1&0&0&0&0&0&0&0\\
 0&1&0&0&1&2&2&0\\
 0&0&1&0&1&1&2&0\\
 0&0&0&1&2&1&0&0
 \end{array}\right).
\]
The last free coefficient is two, so the corresponding vector
is $(2,0,0)$. Suppressing the common third coordinate, the set
of centers is
\[
                     (0,0),\ (2,2),\ (1,2),\ (2,0).
\]
Equality of the products at $(0,0)$ and $(2,0)$ forces $Y_0=0$.
Comparing $(2,2)$ and $(1,2)$ forces $Y_0=2$. This contradiction
persists under all extensions of $\F_3$ for this fixed row choice.

\subsection{A second check using arbitrary matrices}

To bypass the translated-diagonal lemma computationally, retain
the same first-stage enumeration and elimination. Instead of
the three tests, enumerate the entire free matrix $Y$ of rank
at most one. Every nonzero choice can be written uniquely as
$uv\trp$ once the first nonzero entry of $u$ is set to one.
This gives
\[
                          1+(3^l-1)^2/2
\]
choices including zero. For every candidate compute each
$\diag(d_y)-c_yY$ directly. Test that every nonzero row is
proportional to the first nonzero row by comparing all coordinates
against one nonzero pivot. This uses no Hamming distance or
determinant classification. The work is
\[
 \begin{array}{c|r|r|r}
    l&\text{arrays}&\text{matrices per array}&\text{matrix choices}\\ \hline
    5&72&29283&2108376\\
    3&152&339&51528
 \end{array}
\]
and no solution is found. Both counts use the same support
enumeration, the minimum test and the pivot reduction. Thus the
second count tests precisely the last part independently. It does
not check the mathematical reduction to a grouped side.

\subsection{Checking every support by small scalar fibers}

The most delicate shared steps in the two calculations are the passage to
affine orbits and the elimination on the complementary columns.
Here is a check which uses neither. Its final obstruction uses
only necessary conditions, which makes it sufficient for a negative
conclusion.

Choose the subset of used labels directly, in increasing order.
Write one group index at each label. The first is one, and each
subsequent index is either an already written index or the least
positive integer not yet used. Require exactly $m$ indices. Every
partition of the used subset has one encoding, by ordering its
groups by first appearance. Fix the first sign to be positive and
vary all the other signs. Thus the number of signed instances is
\[
       \sum_{s=m}^{8}\binom{8}{s}
       \left\{\begin{matrix}s\\ m\end{matrix}\right\} 2^{s-1},
\]
where braces denote a Stirling number of the second kind.

We use the length-eight Walsh transform of each ternary vector,
computed by three rounds of replacing pairs $(a,b)$ by
$(a+b,a-b)$. At round $i$, starting with $i=0$, pair labels
which differ in bit $i$, placing the sum at the label with this bit
zero. The three operators act on different factors of the tensor
cube, so their product is $H_3$. Precomputation requires only $3^8$
inputs. The grouped rows have disjoint supports before transformation.
Consequently, to look up a combination of them, one can add their
individual base-three indices after scalar multiplication of the
digits, with no carries.

Stop a case as soon as a combination of coefficient sum one has
weight below $l$. In every surviving case at least one combination
has weight exactly $l$. Use the \emph{last} such combination in
lexicographic order and denote it by $v$, with support $B$. Write
$C$ for the complement of $B$. As before, label the bases by $B$ so
that the summands on $B$ are the diagonal units divided by the
corresponding $v_i$. No column of the grouped matrix $A$ is rescaled
in this calculation.

For every scalar tuple $x\in\F_3^C$, tabulate $A_C x$. This produces
fibers of a function on at most $3^5$ elements. The fiber over zero
always has three members. Write it as $\{0,w,-w\}$. For each
$i\in B$ the vector $d_i$ of diagonal entries at $(i,i)$ of the
remaining unknown matrices must belong to the fiber over
\[
                       \one_m-v_i^{-1}A_{\cdot i}.
\]
Every off-diagonal tuple at $(i,j)$ must be $b_{ij}w$ for some
scalar $b_{ij}$. For tuples on $C$ write $\odot$ for entrywise
multiplication. Vanishing of principal minors of size two implies
\[
             d_i\odot d_j\in\langle w\odot w\rangle
                  \quad(i\ne j).
\]
If this product is nonzero then $b_{ij}$ and $b_{ji}$ are nonzero.
For each $h$ distinct from $i,j$ take the minor with rows $i,h$
and columns $j,h$. It gives
\[
            b_{ij}(w\odot d_h)=b_{ih}b_{hj}(w\odot w),
            \qquad w\odot d_h\in\langle w\odot w\rangle.
\]
This second condition can reject choices that pass all the principal
minor tests. Neither test requires construction of the off-diagonal
tuples. Each fiber of diagonal choices is empty or has size three,
so at most $3^l$ choices need to be tested.

The following are the totals. The last column counts cases which
pass the weight screen and fail the minor tests. No diagonal choices
survive.
\[
 \begin{array}{r|r|r|r}
 m&\text{support patterns}&\text{signed instances}&\text{minor exclusions}\\ \hline
 3&7770&384384&21504\\
 5&2646&220416&27328\\
 \end{array}
\]
The check shares the theoretical reduction to one grouped side
and the rank argument at minimum weight. It checks the use of
symmetry and the subsequent elimination in the first enumeration
by dispensing with both operations.

\paragraph{Scope of the computation.}
The field has three elements throughout this classification.
The obstruction for each fixed weight choice survives field
extension by Corollary~\ref{cor:descent} or the distance test.
Additional first-side weight choices in an extension fall outside
the enumeration. No inference about $X_{3,5}$ over the rationals
or the complex numbers is drawn from this calculation.

\section{Returning auxiliary pairs on the same two edges}
\label{sec:catalysis}

Suppose each pair of parties can borrow an additional maximally
entangled pair, to be returned along the same edge. Does this
permit a larger split on the sum boundary? There is a reason to
ask this even when the borrowed dimensions are very large. A
local map can mix the borrowed labels with the original ones and
need not keep a visible copy of the borrowed state throughout.

Catalysis in bipartite pure-state transformations was studied
by Jonathan and Plenio \cite{JP}. Chen, Chitambar, Duan, Ji and
Winter \cite{Catal} study stochastic multipartite catalysis. Here
the allowed auxiliary tensors and target tensors have the same
two prescribed edges. The operations are exact restrictions.
In particular this question differs from spending an auxiliary
pair on an edge joining the two different pairs, as in the
construction of \cite[Appendix C.3]{Eto}.

\subsection{A block form of the sum bound}

Write $T_C\boxtimes X_{r,s}$ for the product with like legs grouped,
where $r,s\ge1$. Thus the coefficient matrix in the repeated-index
description is $C\otimes J_{r,s}$, with $J_{r,s}$ the rectangular
all-ones matrix. If $C$ is $N$ by $N$ then the new input alphabets
have sizes $Nr,Ns$. The matrix still has rank $\rk C$. Applying
the rectangular inequality \eqref{eq:rect} alone would give a
poor bound when $r,s$ are large.

\begin{lemma}\label{lem:blockmatrix}
The restriction $X_{M,L}\le T_C\boxtimes X_{r,s}$ exists exactly
when there are $M$ by $M$ matrices $P_x$ of rank at most $r$
and $L$ by $L$ matrices $Q_y$ of rank at most $s$ with
\begin{equation}\label{eq:large}
                    \sum_{x,y} C_{xy} P_x\otimes Q_y
                         =I_M\otimes I_L .
\end{equation}
If $C$ is invertible and square of order $N$, then
\begin{equation}\label{eq:ceiling}
                   \left\lceil M/r\right\rceil
                   +\left\lceil L/s\right\rceil\le N+1 .
\end{equation}
\end{lemma}
\begin{proof}
For a fixed $x$, sum the outer products of the two local images
of $(x,i)$ over $1\le i\le r$. This gives $P_x$. Similarly sum
over the $s$ labels for each $y$ on the other side. The coefficient
$C_{xy}$ is independent of both auxiliary indices, giving
\eqref{eq:large}. Conversely a matrix of rank at most $r$ is
a sum of $r$ outer products, allowing zero summands. Use their
factors as the images of the $r$ corresponding basis vectors,
and do the same for $Q_y$. The choices for different $x$ and $y$
are independent, so this constructs four linear maps.

Now vectorize the matrices as before. The two spans have dimensions
summing to at most $N+1$. A basis of the first chosen from the
$P_x$ expresses $I_M$ as a sum of matrices of rank at most $r$.
It must have at least $\lceil M/r\rceil$ members. The analogous
argument on the other side proves \eqref{eq:ceiling}.
\end{proof}

\subsection{A rank estimate for a nearly minimal decomposition}

Equality in \eqref{eq:ceiling} entails the smallest possible span
on both sides. The following estimate controls the lower-rank
elements of such a span. Its proof applies in all characteristics.

\begin{lemma}\label{lem:nearbasis}
Suppose $P_1,\ldots,P_a$ have rank at most $r$ and sum to $I_M$.
Let $\delta=ar-M$ with $0\le\delta<r$. If exactly $k$ of the
scalars $z_1,\ldots,z_a$ are nonzero, then
\[
                \rk\left(\sum_i z_i P_i\right)\ge kr-2\delta .
\]
If $2\delta<r$, every nonzero element of rank at most $r$ in their
span is a multiple of one basis element.
\end{lemma}
\begin{proof}
Factor $P_i=B_iD_i$ with inner dimension $r$, padding by zeros
if necessary. Concatenate the $B_i$ horizontally and the $D_i$
vertically, giving $B,D$ with $BD=I_M$. Thus $D$ embeds an
$M$-dimensional space in $\K^{ar}$ and the kernel of $B$ has
dimension $\delta$. Write
\[
              Z=\diag(z_1 I_r,\ldots,z_a I_r).
\]
Then $\sum_i z_iP_i=BZD$. The image of $ZD$ has codimension
at most $\delta$ in the $kr$-dimensional image of $Z$, since
the domain restricted by $D$ has codimension $\delta$. Applying
$B$ loses at most $\delta$ further dimensions. This proves the
estimate. If at least two coefficients are nonzero and $2\delta<r$,
the rank is strictly greater than $r$. Finally none of the
$P_i$ can vanish or be dependent on the others, since an expression
for $I_M$ with $a-1$ terms of rank at most $r$ is impossible.
\end{proof}

The strict inequality has a concrete role. Over $\Q$ take
$r=2,M=3$ and
\[
  P_1=\diag(1,0,t),\qquad P_2=\diag(0,1,1-t),
          \qquad t\notin\{0,1\}.
\]
They sum to $I_3$, yet $(1-t)P_1-tP_2$ has rank two and uses
both terms. Here $\delta=1$. Appending disjoint identity blocks
of size two preserves the same phenomenon at every larger
number of terms. This example concerns a matrix span, and does
not by itself construct a catalytic tensor restriction.

\subsection{Cancellation at equality and a neighborhood}

\begin{theorem}\label{thm:cancellation}
Let $C$ be invertible of order $N$. Put
\[
         a=\lceil M/r\rceil,\quad b=\lceil L/s\rceil,\qquad
         \delta=ar-M,\quad\epsilon=bs-L .
\]
Suppose $a+b=N+1$ and $2\delta<r$, $2\epsilon<s$. Then
\begin{equation}\label{eq:cancel}
     X_{M,L}\le T_C\boxtimes X_{r,s}
                \quad\Longleftrightarrow\quad X_{a,b}\le T_C .
\end{equation}
\end{theorem}
\begin{proof}
The reverse implication holds without the hypotheses on the
deficits. Tensor a restriction with the identity on the auxiliary
pair and project the resulting dimensions $ar,bs$ down to $M,L$.

For the forward implication use Lemma~\ref{lem:blockmatrix}.
Equality in the dimension bound fixes the span dimensions to be
$a,b$. Choose a basis of the first among $P_x$. Express $I_M$
in this basis. Every coefficient must be nonzero, by the rank
bound on a sum of $a-1$ terms. Rescale the basis so that its
members $P'_i$ sum to $I_M$. Lemma~\ref{lem:nearbasis} implies
every nonzero $P_x$ is a scalar multiple of just one $P'_i$.
Do the same on the second side with a basis $Q'_j$ summing to
$I_L$. Write the scalar lists as $u_i(x),v_j(y)$, respectively.
They have disjoint supports within each family.

In the basis $P'_i\otimes Q'_j$ the right side of
\eqref{eq:large} has every coefficient equal to one. Thus
$u_i\trp C v_j=1$ for all $i,j$. The grouping construction now
gives $X_{a,b}\le T_C$. The argument only identifies coefficients
in the two spans. It does not require a simultaneous block
diagonalization of the original matrices.
\end{proof}

\begin{corollary}\label{cor:catal}
For $a+b=N+1$, a pair $X_{r,s}$ returned on the same edges cannot
enable the restriction of $T_C$ to $X_{a,b}$. In symbols,
\[
      X_{a,b}\boxtimes X_{r,s}\le T_C\boxtimes X_{r,s}
                    \quad\Longleftrightarrow\quad X_{a,b}\le T_C .
\]
In particular, over any field of characteristic different from two
and with $N=2^h$, the maximum of $ab$ attainable from
$\CZ^{\otimes h}$ with any such catalyst is at most $N^2/4$
for $h\ge3$. It is exactly $16$ at $h=3$.
\end{corollary}
\begin{proof}
Use $M=ar$ and $L=bs$. The deficits vanish and the product
on the left has the required dimensions. For the assertion on
products, Lemma~\ref{lem:blockmatrix} excludes sums above the
boundary. Apply Theorem~\ref{thm:main} on the boundary, and
$ab\le N^2/4$ below it. The integral three-copy construction
works with trivial or untouched auxiliary labels.
\end{proof}

Theorem~\ref{thm:cancellation} gives a loss estimate even if an
auxiliary resource need not be fully returned. Starting with
three copies and auxiliary dimensions $r,s$, a target with
\[
                      M>\tfrac72 r,\qquad L>\tfrac92 s
\]
is impossible. Indeed the ceilings are at least four and five.
A larger sum is already excluded. At equality the two deficits
are strictly smaller than the half-block thresholds, forcing an
unassisted $(4,5)$ restriction. This conclusion holds for unequal
auxiliary dimensions, however large they may be.

\subsection{What can be borrowed on different edges?}

For perspective, change the assistance to a single pair on $a',b'$
and allow it to be consumed. The Walsh sign can then be canceled
at once if this pair has dimension $N$. To see it, expand its
label $j$ over the $N$ binary words. Leave $a,b$ unchanged, send
$(x,j)$ at $a'$ to $\delta_{xj}e_x$, and send $(y,j)$ at $b'$
to $(-1)^{j\cdot y}e_y$. Exactly one summand remains at each
$x,y$, with coefficient $(-1)^{2x\cdot y}=1$. This is the
tensor-power version of the sign removal in \cite[Lemma C.7]{Eto}.

In this example the required auxiliary dimension for the full
$X_{N,N}$ output is exactly $N$ when the other two legs are
unchanged up to basis, and in fact even without that qualification.
Flatten across $aa'\mid bb'$ before the maps. The rank there is
$N$ times the dimension of the assisting pair. This is an upper
bound on output rank, so it cannot provide the desired lower
estimate by itself. Instead use that the maps on $a,b$ must be
invertible. After moving their inverses to the opposite members
of the output pairs by transposition, the maps on $a,b$ may be
taken to be identities. This follows from
$(M\otimes I)\sum_i e_i\otimes e_i
=(I\otimes M\trp)\sum_i e_i\otimes e_i$.
For each fixed label pair $x,y$ the remaining two maps must
then have output $H_{xy}^{-1}e_x\otimes e_y$. Extract its
$(x,y)$ coordinate. With auxiliary dimension $d$ this gives
\[
                       H_{xy}^{-1}=\sum_{j=1}^d p_{xj}q_{yj}
\]
for scalars determined by the two maps. The entrywise reciprocal
of $H$ is $H$ itself, of rank $N$, proving $d\ge N$.

More generally for a full-support $N$ by $N$ coefficient matrix
the same argument gives the exact cost on the crossed edge:
\[
       d_{\min}=\rk\big((1/C_{xy})_{x,y}\big).
\]
The upper estimate follows from any rank factorization by mapping
$(x,j)$ and $(y,j)$ to the corresponding scalar multiples of $e_x$
and $e_y$. If a coefficient vanishes then the two unassisted legs
cannot be surjective onto all label pairs jointly, so $X_{N,N}$
is impossible for every $d$. The formula uses entrywise reciprocal,
which need have no connection with the matrix inverse.

\section{Finite products and the limit question}\label{sec:rates}

We finish by recording what the exact calculations say about
repeated extraction. In particular, there are two inequivalent
ways in which one might try to infer a balanced extraction from
a product bound. One is valid after doubling the number of
copies. The other, at a fixed number of copies, is not justified
by the product alone.

For a fixed field of characteristic different from two write
\[
 P_h=\max\{ml:X_{m,l}\le\CZ^{\otimes h}\},\qquad
 B_h=\max\{m:X_{m,m}\le\CZ^{\otimes h}\}.
\]
These are maxima of nonempty finite sets by the single-leg ranks.
Set $P_0=B_0=1$. Their values for the first three powers are
\[
 \begin{array}{c|rrrr}
 h&0&1&2&3\\\hline
 P_h&1&2&6&16\\
 B_h&1&1&2&4
 \end{array}
\]
by the classification and the integral maps.

\begin{proposition}\label{prop:limits}
The two limits below exist and agree:
\[
          \lim_{h\to\infty}\frac{\log_2 P_h}{h}
          =\lim_{h\to\infty}\frac{2\log_2 B_h}{h}
          =\sup_{h\ge1}\frac{\log_2 P_h}{h}.
\]
Over $\Q$ and its extension fields the common value lies between
$\frac14\log_2 44$ and $2$. The integral construction alone gives
the lower bound $4/3$ in every characteristic different from two.
\end{proposition}
\begin{proof}
Both sequences are supermultiplicative by
Proposition~\ref{prop:monoid}. Their logarithms are bounded above
by $2h$ and $h$ respectively, by the single-leg ranks. For a fixed
block size $k$ write $h=dk+r$ with $0\le r<k$. We have
$\log_2 P_h\ge d\log_2 P_k$, giving the supremum formula by
taking a lower limit and then varying $k$. The argument for $B_h$
is identical. Since $B_h^2\le P_h$, the second limit is at most
the first. Conversely if $(m,l)$ attains $P_h$, combine it with its
transpose on another $h$ copies to obtain $(ml,ml)$. Thus
$B_{2h}\ge P_h$, proving the reverse comparison. For the numerical
lower bounds use the three-copy maps and, over $\Q$, the
four-copy construction of \cite[Remark C.10]{Eto}.
\end{proof}

The finite sum restriction is sharp for every $h$, but at
large powers it supplies only
\[
               \frac{\log_2 P_h}{h}\le 2-\frac2h
                          \qquad (h\ge3).
\]
The constant improvement in the numerator disappears in the
limit. This is one reason to distinguish finite transformations
from estimates obtained by interpolation or asymptotic restriction
\cite{VCW,CVZ,CLSW}. In the reverse direction, a favorable
asymptotic conversion need not give the desired four maps on
three copies.

\subsection{Block products versus joint maps}

For a comparison at finite length define $P_h^{[d]}$ using maps
that first perform independent pair extractions on disjoint
blocks of at most $d$ copies and then combine the resulting
pairs. Subsequent local maps on the extracted pairs cannot
increase either dimension beyond the corresponding product,
by the single-leg ranks. Thus
\begin{equation}\label{eq:blocks}
       P_h^{[d]}=\max\left\{\prod_{i=1}^{d}P_i^{a_i}:
                          \sum_{i=1}^d ia_i=h,\ a_i\in\Z_{\ge0}\right\}.
\end{equation}
This formula is specific to protocols that have already produced
independent pairs at the intermediate stage. It does not cover
protocols keeping a different intermediate tensor.

\begin{corollary}
For every $j\ge0$,
\[
         P_{3j}^{[3]}=16^j,\qquad
         P_{3j+2}^{[3]}=6\cdot16^j .
\]
For $j\ge1$ one has $P_{3j+1}^{[3]}=36\cdot16^{j-1}$, and
$P_1^{[3]}=2$.
\end{corollary}
\begin{proof}
Two singleton blocks can be replaced by a double at a gain
since $2^2<6$. A singleton and a double can be replaced by
a triple since $2\cdot6<16$. A singleton and a triple can be
replaced by two doubles since $2\cdot16<6^2$. Thus, for $h>1$,
no maximizing decomposition uses a singleton. Three doubles
can be replaced by two triples since $6^3<16^2$. The remaining
number of doubles is zero, one or two and is fixed by the residue
of $h$ modulo three. This gives all the formulas.
\end{proof}

In particular the best such product at four copies is $36$.
The rational product $44$ is strictly larger. This comparison
makes explicit the benefit of a joint map over all four copies.
A second distinction is that rational three-copy optimality gives
a uniform result after reduction to positive characteristic because
we have an integral certificate. A rational formula with denominators
would require checking which primes remain admissible.

\subsection{Questions left by the finite calculation}

\paragraph{The other three-copy comparison.}
Does $(3,5)$ occur over $\Q$ or over $\C$? A positive answer would
enlarge the set of attainable pairs without changing its maximum
product. Over $\F_3$ the proof of Theorem~\ref{thm:F3} rules it out.
For a characteristic-zero search the first decision is which
side to group. If the three-dimensional pair is grouped, the scalar
column count in Section~\ref{sec:pairing} forces at least two
scalar columns. One can translate one of these to zero and
normalize the row sums. If the five-dimensional side is grouped,
the minimum test has a smaller target weight but more free row
weights. The two cases require different analyses.

\paragraph{Large powers.}
Can one bound $P_h$ by $(4-\eta)^h$ for an absolute
$\eta>0$ for all sufficiently large $h$ over $\Q$?
One would have to control a growing distance from the sum
boundary. The argument proving Lemma~\ref{lem:span} uses the
exact identity $HU_0=V^\perp$. With a strict inclusion one only
knows that a translate remains in a larger space, and the
proportionality classes need not be preserved.

\paragraph{Catalysts.}
Corollary~\ref{cor:catal} covers every returned product of the
two requested edges. An auxiliary tensor with a different pattern
of entanglement need not produce the two independent rank bounds
of Lemma~\ref{lem:blockmatrix}. Even the example of a consumed
edge at the end of Section~\ref{sec:catalysis} changes the attainable
dimensions completely. The exact cancellation statement proved
here has no such general hypothesis.

\appendix
\section{Reproducing the certificates}\label{sec:reproduction}

All scalar checks are over
the integers, explicit residue fields, or the ring
$\Z[t]/(t^2+t-1)$. No numerical tolerance is used.

\subsection{Construction and dimension checks}

The integral test accumulates
four-index output coefficients using the signs of the source
itself. This is independent of the intermediate table
\eqref{eq:table}. The quadratic check represents a ring element
by $(a,b)$ for $a+bt$. Multiplication is
\[
              (a,b)(c,d)=(ac+bd,\ ad+bc-bd).
\]
The check uses $1/t=1+t$ and $v_0=-2-t$. After the row factors
$-t$ at zero and $1+t$ elsewhere and the column factors $1$ at
zero and $-1$ elsewhere, it requires every output to be $(1,0)$.

The extreme splits are tested on dimensions $2$ through $512$
running over powers of two. The scalar equation of
Lemma~\ref{lem:mixed} is tested for every pair of nonzero elements
and both signs in all odd prime fields up to order $31$. In
particular the ternary case has no nonzero scalars other than
the two signs.

The dimension check forms $C_*$ and perturbs one weight at a
time by one. This evaluates the actual differential of the
normal minors, even in characteristic two. With one weight varying,
only one row or column of the block matrix changes, so each
two-by-two minor is affine in this parameter. Subtracting its
value at zero, which is zero, therefore yields its derivative.
This gives invertibility and independence in each of the $256$ cases with
$3\le m,l\le10$ in characteristics $2,3,5,7$. This is a check
on the explicit chart, not an enumeration of all support patterns.

\subsection{Exact finite exclusion}

Three calculations test the exclusion in Section~\ref{sec:ternary}.
The first reduces the $224$ remaining systems to translated diagonal
matrices. The second tests the $2159904$ choices of a free matrix
directly. The third dispenses with the affine symmetry reduction.
It starts with $384384+220416=604800$ signed instances, of which
$21504+27328=48832$ pass the weight test. No diagonal choices
satisfy all of the required minor conditions.

The first two calculations require some care in the treatment
of exceptional cases. A minimum greater than $l$ would leave the
minimum-support reduction inapplicable. A consistent family of
determinant equations would require examination of a possible
solution. Neither event occurs. The following steps specify the
count with affine symmetry. The two dimensions play different
roles even though the starting Walsh matrix is symmetric.
\begin{quote}\small
\begin{enumerate}
\item For $m=3,5$, set $l=8-m$. Start with an empty collection
of covered support patterns.
\item For each partition of nine labels into $m+1$ classes,
drop the class of the ninth label and sort the remaining masks.
If already covered, continue. Mark all affine images as covered.
\item For every normalized sign assignment, form $A$. Choose a
minimum weight combination with coefficient sum one. If its
weight is less than $l$, continue. Require equality otherwise.
\item Divide its nonzero columns by their values in the
combination. Move those columns to the right side as diagonal
coefficients of $J-A_B$. Reduce only on the complementary columns.
Require exactly $m-1$ pivots and no inconsistent row.
\item Optionally enumerate the free matrices and require that
each produce a pivot matrix with rank at least two. Independently,
use the fixed ranks, the distances and the two-coordinate determinant
test to certify failure. Record the first reason.
\end{enumerate}
\end{quote}

To verify the counts with a different ordering of masks,
one may use any representative from each affine orbit. The minimum
histogram is invariant under the induced signed column permutations.
The allocation of failures to different elimination steps can
depend on the chosen minimum and pivot order. The aggregate verdict
is invariant since the reductions are equivalences.

\paragraph{Use of generative AI.}
Generative AI was used extensively in developing and checking the
mathematical arguments, searching the literature, drafting the
manuscript and carrying out the finite calculations. The calculations
and their hypotheses are specified above. No independent human
review or proof-assistant certification is claimed.

\end{document}